\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\proofloc}[2]{\hyperref[#1]{#2, p.~\pageref*{#1}}}
\newcommand{\place}[1]{\phantomsection\label{#1}}
\newcommand{\currentheading}{}
\newtheorem*{statement}{\currentheading}
\newcommand{\startresult}[1]{\renewcommand{\currentheading}{#1}\begin{statement}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\smallheading}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\itemline}[1]{\par\smallskip\noindent\hangindent=1.7em\hangafter=1\makebox[1.7em][l]{#1}\ignorespaces}
\newcommand{\entry}[3]{\noindent\hangindent=3.7em\hangafter=1\makebox[3.7em][l]{\if\relax\detokenize{#2}\relax\else\hyperref[#1]{#2}\fi}\hyperref[#1]{#3}\nobreak\leaders\hbox to .65em{\hss.\hss}\hfill\nobreak\hspace{.4em}\pageref{#1}\par}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Photon correlations and classical simulation of Haar boson sampling},pdfsubject={boson sampling, Haar interferometer, photon correlations, permanent, total variation}}
\title[Photon correlations and Haar boson sampling]{Photon correlations and classical simulation of Haar boson sampling}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{December 2026}
\subjclass[2020]{Primary 81P68, 60B20; Secondary 68Q12, 60F05}
\keywords{boson sampling, Haar interferometer, photon correlations, permanent, total variation}
\begin{document}
\begin{abstract}
For every \(t=o(\sqrt n)\) we construct two preparations of \(n\) photons with identical internal marginals on every \(t\) inputs and identical optical correlations through order \(t\) in every interferometer. In a Haar interferometer their full count laws have limiting total variation distance \(1/e\). One approaches the ideal boson law and the other admits a classical sampler. The scale \(\sqrt n\) is sharp for determining the weight on symmetric internal states to fixed accuracy.

With bounded mean defect under swaps the entire spatial experiment is asymptotically equivalent to one observation of density \((1-\theta+\theta z)e^{-z}\), where \(\theta\) is the symmetric weight. For independent pure inputs this weight is a Gram permanent divided by \(n!\). We recover it from pairwise squared overlaps with uniform additive error of optimal order \(1/n\).

One distinguishable photon with unobserved label or one uniformly lost photon suffices for classical simulation. The results cover all mode counts \(M\ge n\) with one photon per occupied input and include collisions.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\section*{Introduction}\label{opening}
Draw one uniform complex unit vector in the occupied input space and send it through the given interferometer. Draw \(n\) labels independently from the squared moduli of that one output vector. Return their counts. Denote this law by \(q\) and the law of identical photons by \(p\). For a square interferometer \(q\) is exactly uniform on weak compositions.

With every photon detected, the limiting error of this sampler for identical photons is \(1/e\). Give one photon an orthogonal internal label. If the detector reports only the combined spatial counts, the error tends to zero. This holds simultaneously for every choice of the exceptional input. The sampler need not know that choice.

How much of the interference can be inferred from the lower correlations? In \hyperref[threshold]{Part X} we construct two preparations using only singlet pairs, identical qubits, permutations and common rotations. All their correlations up to a prescribed order \(o(\sqrt n)\) agree identically as functions of the circuit. Yet their full laws approach \(p\) and \(q\), respectively. The upper bound comes from a polynomial in the sum of swaps. For \(64\) photons the two states in \hyperref[smallcase]{X.2} have identical one-, two- and three-photon marginals, yet the probabilities of symmetry are \(31/33\) and zero.

The link is a formula for an internal density \(\rho\) with bounded defect (50). With \(\Pi\) the orthogonal projection onto symmetric tensors, the spatial law satisfies
\[
            P_\rho=\theta p+(1-\theta)q+o_{\rm TV}(1),\qquad
                          \theta=\operatorname{Tr}(\Pi\rho).
\]
The error tends to zero in Haar mean. The proof in \hyperref[many]{Part VIII} controls the off-diagonal terms between different assignments of internal labels. The scalar statistical comparison uses full likelihoods. Only the sampling rules carry polynomial cost bounds.

\newpage
\Needspace{8\baselineskip}\section*{Contents}
{\fontsize{9}{10.8}\selectfont\setlength{\parindent}{0pt}
\entry{partI}{I}{\textsc{Uniform simulation over all mode counts}}
\entry{b3}{I.1}{Keeping every output, including repetitions}
\entry{b4}{I.2}{The exact collision factor}
\entry{b5}{I.3}{Cancelling the collision factor}
\entry{b6}{I.4}{Proof of the uniform rate}
\entry{b7}{I.5}{The ideal measurement when \(M/n\to\infty\)}
\entry{b10}{I.6}{Two uniform noise laws and computational meaning}
\entry{partII}{II}{\textsc{Fluctuations at a fixed mode ratio}}
\entry{b12}{II.1}{The experiment and the claim}
\entry{b13}{II.2}{The two inputs and the signed difference}
\entry{b14}{II.3}{The loss scale}
\entry{b15}{II.4}{Why the second moment splits exactly in half}
\entry{b16}{II.5}{The random scale is lognormal}
\entry{b20}{II.6}{The independent exponential comes from one fresh row}
\entry{b21}{II.7}{Keeping every photon and adding unitary noise}
\entry{partIII}{III}{\textsc{Information about the missing photon}}
\entry{b23}{III.1}{The entire measurement on the one-hole space}
\entry{b24}{III.2}{The rotation identity, including the crossed terms}
\entry{b25}{III.3}{The residual for a pure missing label}
\entry{b26}{III.4}{Joint Gaussian measurements and arbitrary spectra}
\entry{b27}{III.5}{What can still be learned from many runs?}
\entry{partIV}{IV}{\textsc{Separation from uniform counts}}
\entry{b29}{IV.1}{The limit for all mode and loss ratios}
\entry{b30}{IV.2}{Reduction to the dilute, positive loss fraction case}
\entry{b31}{IV.3}{Second moment and paired traces as \(n/M\to0\)}
\entry{b32}{IV.4}{Tilting the plane and retaining the scale}
\entry{b33}{IV.5}{Identifying the entire likelihood}
\entry{partV}{V}{\textsc{Symmetric powers and the two-copy weights}}
\entry{b35}{V.1}{The two symmetric powers}
\entry{b36}{V.2}{Uniform estimates for the weights}
\entry{partVI}{VI}{\textsc{Lossless sampling with unobserved internal states}}
\entry{tagA}{VI.1}{One distinguishable photon}
\entry{tagB}{VI.2}{Groups of identical photons and private labels}
\entry{tagrev}{VI.3}{Reversing one deletion}
\entry{tagdilute}{VI.4}{A fresh direction from a second group}
\entry{tagdense}{VI.5}{Two groups with linearly many modes}
\entry{tagalgorithm}{VI.6}{The classical rule for several groups}
\entry{tagignore}{VI.7}{Why the sampler can ignore the tag}
\entry{tagC}{VI.8}{The residual in the presence of private labels}
\entry{partVII}{VII}{\textsc{A coherent superposition of tagged inputs}}
\entry{super}{VII.1}{The symmetric component}
\entry{offdiag}{VII.2}{The estimate for two fixed inputs}
\entry{offdense}{VII.3}{Removal of the two columns at bounded mode ratio}
\entry{offsum}{VII.4}{From one pair to every fixed state}
\entry{scalarlaw}{VII.5}{An equivalent experiment on the positive line}
\entry{partVIII}{VIII}{\textsc{Permutation symmetry and the spatial law}}
\entry{many}{VIII.1}{Internal states of bounded mean defect}
\entry{multipair}{VIII.2}{Retaining one mismatched coordinate}
\entry{multidense}{VIII.3}{A common background and finitely many insertions}
\entry{multisum}{VIII.4}{Summing the interference terms}
\entry{partIX}{IX}{\textsc{The permanent from pairwise measurements}}
\entry{pairs}{IX.1}{A uniform additive estimate}
\entry{pairproof}{IX.2}{Coupling the first row to independent trials}
\entry{pairuniform}{IX.3}{The uniform estimate and its optimal order}
\entry{partX}{X}{\textsc{How many photons determine the interference?}}
\entry{threshold}{X.1}{Agreement of all reduced density matrices}
\entry{localpoly}{X.2}{A local polynomial and an exact moment problem}
\entry{singlet}{X.3}{Two preparations with the same marginals}
\entry{correlation}{X.4}{What all optical correlations determine}
\entry{question}{}{Open question}
\entry{references}{}{References}}
\newpage
\section*{Table of results}
\begingroup\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.13}
\noindent\begin{tabularx}{\linewidth}{@{}L{.238\linewidth}>{\raggedright\arraybackslash}X L{.216\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Statement and proof\\ \midrule
All \(t\)-body marginals & The sharp scale is \(\sqrt n\). Below it the full spatial distance can tend to \(1/e\). & \hyperref[hiding]{X, Theorem I}\newline\proofloc{hidingproof}{Proof}\\
Optical correlations & The same separation holds with exact agreement in every interferometer. & \hyperref[optical]{X, Theorem K}\newline\proofloc{opticalproof}{Proof}\\
Internal qubits & A polynomial approximation problem gives the exact worst ambiguity. & \hyperref[minimax]{X, Theorem J}\newline\proofloc{minimaxproof}{Proof}\\
Bounded swap defect & Only the symmetric weight is needed to specify the limiting spatial law. & \hyperref[manyfull]{VIII, Theorem F}\newline\proofloc{manyproof}{Proof}\\
Every Gram matrix of unit vectors & The squared overlaps give the normalized permanent to optimal order \(1/n\). & \hyperref[weightbound]{IX, Theorem G}\newline\proofloc{pairproof}{Proof}\\
Independent inputs & The number of boxes below the first row is coupled to independent trials. & \hyperref[shape]{IX, Theorem H}\newline\proofloc{shapeproof}{Proof}\\
One orthogonal label & With all photons detected the same sampler works for every tagged input. & \hyperref[tagone]{VI, Theorem A}\newline\proofloc{tagrev}{Proof}\\
Coherent tag & Only the symmetric weight survives in the limiting law. & \hyperref[tagcoherent]{VII, Theorem D}\newline\proofloc{tagproofD}{Proof}\\
One spatial record & Two probability kernels give equivalence to a scalar experiment. & \hyperref[tagscalar]{VII, Theorem E}\newline\proofloc{tagproofE}{Proof}\\
Two or more groups & Simulation for boundedly many nonsingleton groups and arbitrary singletons. & \hyperref[tagmany]{VI, Theorem B}\newline\proofloc{tagrev}{Proof}\\
Private labels & The error is \(\prod_i a_i/e+o_{\mathbb P}(1)\). & \hyperref[tagprivate]{VI, Theorem C}\newline\proofloc{tagproofC}{Proof}\\
\(M\ge n,\ 0\le k<n\) & One direction suffices for all survivor counts, with a uniform error bound. & \hyperref[A-single9]{I, Theorem 1}\newline\proofloc{A-single111}{Proof}\\
One missing photon & The eigenvalues determine the error. It vanishes exactly when the purity vanishes. & \hyperref[How-much11]{III, Theorem}\newline\proofloc{How-much69}{Proof}\\
Identical, no loss & The likelihood ratio under the sampler tends to a mean-one exponential. & \hyperref[A-single18]{I, Theorem 2}\newline\proofloc{A-single152}{Proof}\\
\(n\le M\le Cn\) & The mean square error after loss is \(O_C(n^{-1})\). & \hyperref[One-lost19]{II, Theorem 1}\newline\proofloc{One-lost90}{Proof}\\
Heat noise, \(M\ge n\) & The distance to the evolved sampler is \(e^{-1-tn(M+n-1)/M}+o_{\mathbb P}(1)\). & \hyperref[A-single221]{I, Equation (17)}\newline\proofloc{One-lost294}{Proof}\\
\(M=O(n),\ t=o(1)\) & The same error law holds for the original sampler without heat evolution. & \hyperref[One-lost277]{II, Theorem 4}\newline\proofloc{One-lost294}{Proof}\\
Uniform reference law & The mode and survival ratios determine the limiting distance. & \hyperref[When-B9]{IV, Theorem}\newline\proofloc{When-B27}{Proof}\\
\bottomrule
\end{tabularx}\par\endgroup
\smallskip\noindent{\small Section and equation numbers without a part designation refer to the current part.}\par

\Needspace{10\baselineskip}\section*{Part I. Uniform simulation over all mode counts}\label{partI}
\Needspace{6\baselineskip}
\section*{Uniform error and the ideal experiment}\label{b2}

Start with one photon in each of \(n\) specified modes in an \(M\)-mode Haar interferometer \(U\), \(M\ge n\). Let \(p_k\) be the full count law when exactly \(k\) survive and the lost subset is uniform and unobserved. All probabilities below are conditional on the given circuit. Define \(q_k\) by drawing one uniform complex unit vector \(v\) on the occupied input space, forming \(Uv\), and drawing \(k\) independent labels conditional on this common direction with probabilities \(|(Uv)_i|^2\). Return the counts, including all collisions.

\par\Needspace{6\baselineskip}\place{A-single9}
\par\Needspace{5\baselineskip}\startresult{Theorem 1}
Uniformly in the number of modes and the number of surviving photons,
\[
\mathord{\displaystyle
\sup_{M\ge n}\ \max_{0\le k<n}
\mathbb E_U\,d_{\rm TV}(p_k,q_k)
=O\!\left(n^{-1/6}(\log n)^{2/3}\right).}              \tag{1}
\]
In particular a single uniform unobserved loss suffices for this polynomial-time classical sampler to have vanishing error with high probability over the interferometer. The same bound holds for the expectation of the maximum over \(k<n\) at fixed \(M\).
\end{statement}

\par\Needspace{6\baselineskip}\place{A-single18}
\par\Needspace{5\baselineskip}\startresult{Theorem 2}
At zero loss, for every sequence \(M\ge n\), the \(q_n\)-weighted empirical distribution of \(p_n(x)/q_n(x)\) converges weakly in probability over the circuit to the mean-one exponential distribution. In particular
\[
d_{\rm TV}(p_n,q_n)\ \longrightarrow\ 1/e                \tag{2}
\]
in probability and in mean. Under \(p_n\) the corresponding limiting ratio has the \(\operatorname{Gamma}(2,1)\) law. This distinguishes zero from one loss for a specified sampler. It does not bound the power of other classical algorithms.
\end{statement}

Part II gives sharper estimates when the numbers of modes and photons are comparable. In this part we retain the two-copy weights of Part V before averaging over the output. This permits an estimate uniform in the number of modes.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.1.\enspace Keeping every output, including repetitions}{I.1. Keeping every output, including repetitions}}\label{b3}

Deleting a uniformly selected photon from the counts is the same as reducing the input by one particle. In the symmetric tensor picture, trace over a tensor factor commutes with \(U^{\otimes n}\), and on the all-singleton vector it gives the uniform mixture of one-hole vectors. For \(q\), deletion simply shortens the independent sample. Thus it suffices for (1) to prove the case \(r=n-1\).

Draw \(x\) uniformly from the \(D_{M,r}=\binom{M+r-1}r\) weak compositions of \(r\) in \(M\) modes, independently of \(U\). Put \(P=D_{M,r}p_r(x)\), \(Q=D_{M,r}q_r(x)\). List the occupied output modes, then pad this list with unused distinct modes to length \emph{exactly} \(r\), by a rule depending only on \(x\). Let \(H\) be the \(n\)-by-\(r\) submatrix of \(U^*\) on the active inputs and these outputs. Conditional on \(x\), its law is that of a fixed Haar block, independent of the pattern. Let \(\lambda\) be the eigenvalues of \(H^*H\), with no rescaling. With \(T=\operatorname{Sym}^r H\), \(v_x\) the normalized occupation vector on the padded list, and
\[
\rho=\frac1n\sum_{i=1}^n |1_{\widehat i}\rangle\langle1_{\widehat i}|,
\qquad \sigma=I_{\operatorname{Sym}^r\mathbb C^n}/D_{n,r},
\]
we have
\[
P=D_{M,r}\operatorname{Tr}(\rho T v_xv_x^* T^*),\qquad
Q=D_{M,r}\operatorname{Tr}(\sigma T v_xv_x^* T^*).
\]
The second equality follows by averaging \(v^{\otimes r}\) over a unit vector. Averaging the left and right singular vectors of this block is valid even with singular values pinned at one, by group invariance. In particular
\[
\mathbb E[P\mid x,\lambda]=\mathbb E[Q\mid x,\lambda]
=S:=\frac{h_r(\lambda)}{g_r},\qquad
g_d:=\mathbb E h_d(\lambda)=\frac{D_{n,d}D_{r,d}}{D_{M,d}}.     \tag{3}
\]
Here \(h_d\) is complete homogeneous. For the identity at every \(d\), sum the squared matrix elements of \(\operatorname{Sym}^d U^*\) between the two coordinate subspaces of dimensions \(D_{n,d}\) and \(D_{r,d}\). Each has mean \(1/D_{M,d}\) by irreducibility.

Let \(\mathbb P_*\) be the spectral probability measure with density \(S\) relative to the original spectral law. Set \(V=\mathbb E[(P-Q)^2\mid\lambda]/S^2\), averaging the output as well as singular vectors. Then
\[
2\mathbb E_U d_{\rm TV}(p_r,q_r)
\le \mathbb E_*\min(2,\sqrt V).                     \tag{4}
\]
The bound by 2 uses positivity and (3). In particular no second moment on a discarded set is needed.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.2.\enspace The exact collision factor}{I.2. The exact collision factor}}\label{b4}

Use (5)--(8) of \hyperref[partV]{Part V} for \(d_{m,j},w_j,b_j,\pi_j,H_j\), at the present spectrum. In the two-copy input, the trace of \(\rho^{\otimes2}\) on the \(j\)-summand for \(r-j\) even is \((1+1/n)w_j/2\). For \(\rho\otimes\sigma\), \(\sigma\otimes\rho\), and \(\sigma^{\otimes2}\) it is \(d_{n,j}/D_{n,r}^2\) by taking the partial trace of the invariant projector. Consequently for \((\rho-\sigma)^{\otimes2}\) one subtracts this last quantity \emph{once}. The output weights vanish for \(r-j\) odd. For the other parity their average over \(x\) equals
\[
\overline w_j=w_j F_j,\qquad
F_j=\frac{2^r(M/2)_{(r+j)/2}((M-1)/2)_{(r-j)/2}}{(M)_r},       \tag{5}
\]
where \((a)_d\) is rising factorial. In particular the conditional quadratic form is exactly
\[
V=\sum_{j\equiv r\ (2)} (b_j-c_j)F_j\pi_j,
\qquad c_j=\frac{w_j D_{r,r}^2}{d_{r,j}}.                       \tag{6}
\]
The individual coefficients may be signed.

For a proof of (5), the rotation of two copies of the same occupation \(m\) in one mode has overlap \(P_m(z)\), the Legendre polynomial. The all-mode overlap is their product. Averaging over all weak compositions gives
\[
D_{M,r}^{-1}[t^r]\left(\sum_{m\ge0}P_m(z)t^m\right)^M
=D_{M,r}^{-1}[t^r]\,(1-2zt+t^2)^{-M/2}.
\]
The coefficient of \(P_j(z)\) in the last numerator polynomial is
\[
(2j+1)\frac{(a)_{(r+j)/2}(a-1/2)_{(r-j)/2}}
{((r-j)/2)!\,(3/2)_{(r+j)/2}},\qquad a=M/2.
\]
For instance expand the numerator polynomial as
\(\sum_{k\le r/2}(-1)^k(a)_{r-k}(2z)^{r-2k}/[k!(r-2k)!]\)
and apply (6) of Part V to the monomials. With \(b=(r-j)/2,\ d=(r+j)/2\) the remaining sum after factoring \((2j+1)(a)_r/[b!(3/2)_d]\) is
\(\sum_{k=0}^b(-b)_k(-1/2-d)_k/[k!(1-a-r)_k]=(3/2+d-a-r)_b/(1-a-r)_b\)
by the finite binomial convolution (Chu--Vandermonde). This reduces to the stated coefficient. Dividing by \(D_{M,r}w_j\) gives (5).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.3.\enspace Cancelling the collision factor}{I.3. Cancelling the collision factor}}\label{b5}

For \(0\le d\le 2r\) put \(L_d=\sum_{i=0}^{d-1}\log(1+i/M)\). The following uniform estimate is central.
\[
\log F_j=\tfrac12(L_{r+j}+L_{r-j}-2L_r)+O(1).               \tag{7}
\]
In the first numerator product of (5) the offsets are \(0,2,\ldots,r+j-2\), and in the second they are \(-1,1,\ldots,r-j-3\). Replacing each sum by half the sum of all consecutive offsets starting at zero costs a bounded amount by monotonicity and \(M\ge r+1\). The initial negative offset also costs a bounded amount. The constants throughout are absolute.

Put \(g_d^0=d!D_{n,d}D_{r,d}/n^d\). Thus
\[
g_d=(n/M)^d g_d^0 e^{-L_d},\qquad
\mathbb E_*[h_d/h_r]=g_d/g_r.                            \tag{8}
\]
There are two consequences. First, by Cauchy--Schwarz and (7),
\[
F_j\mathbb E_*\sqrt{H_j}
\le F_j\frac{\sqrt{g_{r+j}g_{r-j}}}{g_r}
\le C\frac{\sqrt{g^0_{r+j}g^0_{r-j}}}{g^0_r}.                 \tag{9}
\]
Second, by concavity of the logarithm,
\[
\log F_j+L_r-L_{r-j}-j\log(1+r/M)\le C.                     \tag{10}
\]
Indeed the half-sum of log factors with offsets \(r-j,\ldots,r+j-1\) is bounded by \(j\log(1+r/M)\). These estimates retain the cancellation when the factors themselves are exponentially large.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.4.\enspace Proof of the uniform rate}{I.4. Proof of the uniform rate}}\label{b6}\label{A-single111}

Write \(\ell=\lceil r^{2/3}(\log r)^{1/3}\rceil\) and \(J=A\ell\) for a sufficiently large fixed integer \(A\). For large \(r\), \(J<r\). On \(j\le J\), the explicit remainders in (12) of Part V give, with \(C_A\) independent of \(M\),
\[
|b_j-c_j|\le C_A\,r^{-1/3}(\log r)^{4/3}=:\eta .
\]
Both leading terms are two. The right hand side of (9) is bounded in this range. Indeed \(\log g^0_d\) has, apart from a constant and a linear function of \(d\), the form
\(\log\Gamma(n+d)+\log\Gamma(r+d)-\log\Gamma(d+1)\).
Its second derivative at \(d=r\) is \(O(r^{-2})\) and its fourth derivative in this range is \(O(r^{-3})\) by Stirling or the polygamma series. The symmetric second difference is \(O(j^2/r^2+j^4/r^3)=o(1)\).

To sum without a factor of \(J\), group the indices at which \(2^a\le F_j<2^{a+1}\), \(a\ge0\). For each nonempty group let \(j_a\) be its first index. By positivity and telescoping, its total \(\pi\) mass is at most \(H_{j_a}\). Terms with \(F_j<1\) have total weighted mass at most one. Therefore
\[
\mathbb E_*\sqrt{\sum_{j\le J,\ j\equiv r\ (2)}F_j\pi_j}
\le 1+\sum_{a\ge0}2^{(a+1)/2}\mathbb E_*\sqrt{H_{j_a}}
\le 1+C\sum_{a\ge0}2^{-a/2}=O(1).                               \tag{11}
\]
Empty groups are omitted. Thus the small-index contribution to (4) is at most \(O(\sqrt\eta)\).

For the tail, use Markov with (8) simultaneously for \(d=r+\ell\) and \(d=r-j\), \(J<j\le r\). Except on a set of tilted probability \(O(r^{-3})\),
\[
h_d/h_r\le r^4 g_d/g_r.
\]
The sequence \(h_d\) is log concave by the two-row Schur identity \(h_d^2-h_{d-1}h_{d+1}=s_{(d,d)}\ge0\). Hence
\[
h_{r+j}/h_r\le (h_{r+\ell}/h_r)^{j/\ell}\qquad(j\ge\ell).
\]
By the uniform Stirling estimate \(\log g^0_d=rf(d/r)+O(\log r)\) from (20) of Part V, \(f'(1)=\log4\), \(f''(1)=0\), and \(L_{r+\ell}-L_r\ge\ell\log(1+r/M)\),
\[
\log(h_{r+j}/h_r)
\le j\log(n/M)+j\log4-j\log(1+r/M)
+Cj(\log r)^{2/3}r^{-2/3}.
\]
Combining the estimate for \(r-j\) with this one, using (10) of this part and (11) of Part V for \(\log b_j\), and writing \(z=j/r\), gives
\[
\log(b_j F_j H_j)\le
-r I(z)+C\big(\log r+j(\log r)^{2/3}r^{-2/3}\big)
\]
with precisely the positive rate of (13) of Part V. Since \(I(z)\ge c z^3\), take \(A\) sufficiently large that this is at most \(-6\log r\) for every \(j>J\). The upper bound for the tail in (6) discards the nonpositive \(-c_jF_j\pi_j\) and uses \(\pi_j\le H_j\). Thus the tail adds at most \(r^{-5}\) to the upper bound on \(V\) on the good event. On its complement use the cutoff 2 in (4). This proves (1).

The proof only needs first moments of character coefficients, positivity and the two-copy identities. In particular even when \(M=n\) there is no assumption of a continuous density for the singular values.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.5.\enspace The ideal measurement when \(M/n\to\infty\)}{I.5. The ideal measurement when M/n tends to infinity}}\label{b7}\label{A-single152}

For the proof of (2) we first treat this regime. Let \(y\) be uniform among the \(D_{M,r}\) outcomes at \(r=n-1\). Given \(y\), choose \(i\) with probability \((y_i+1)/(M+r)\), and set \(x=y+e_i\). Then \(x\) is uniform at size \(n\) and the reverse transition deletes a uniform particle. Call \(i\) fresh when \(y_i=0\). Write \(s_y=|\operatorname{supp} y|\), \(d=M-s_y\), and \(a_y=d/(M+r)=1-O(n/M)\). Conditional on freshness, \(i\) is uniform among the \(d\) unused modes.

Use normalized probabilities \(P_y,Q_y\) at size \(r\) and \(P_x,Q_x\) at size \(n\). Reveal \(y\) and the \(s_y\) occupied rows of the full Haar unitary. Write \(\mathcal H\) for these data. Both \(P_y,Q_y\) are \(\mathcal H\)-measurable, and the conditional mean of \(P_x\) given \(\mathcal H\) and freshness is \(B_y\). Define \(C_y\) likewise for \(Q_x\). By the deletion identity averaged over the new index and the remaining unitary,
\[
P_y=a_y B_y+R_y,\qquad Q_y=a_y C_y+T_y ,
\]
where \(R_y,T_y\) are nonnegative and have expectations \(O(n/M)\), since for each fixed output the normalized Haar mean is one. Also each of \(B_y,C_y\) has Haar mean one at fixed \(y\). It follows from (1) that
\[
\mathbb E\big(|B_y-Q_y|+|C_y-Q_y|\big)=o(1).                    \tag{12}
\]
Conditional on the reveal and a fresh label, \(P_x=B_y E_d\) where \(E_d\) has law \(d\,\operatorname{Beta}(1,d-1)\). Indeed the permanent is linear in the fresh row and this row is uniform on the sphere in the \(d\)-dimensional orthogonal complement. Define an independent auxiliary variable of the same law when \(B_y=0\).

To conclude we need \(Q_x\) itself to be close in mean to \(Q_y\). We prove this through a statement about estimating the common direction from a sample.

\Needspace{6\baselineskip}
\subsection*{A posterior overlap estimate}\label{b8}

Let \(\nu\) be uniform on unit vectors of the active space. Define
\[
L_y(v)=\frac{(M)_r}{\prod_j y_j!}\prod_{j:y_j>0}|(Uv)_j|^{2y_j},
\qquad Q_y=\int L_y(v)\,d\nu(v),\qquad
A_y=Q_y^{-1}\int vv^* L_y(v)\,d\nu(v).
\]
Vectors are embedded in the input space. The density proportional to \(L_y\) is the conditional law of the common direction for the comparison sample. We show
\[
\mathbb E[Q_y\operatorname{Tr}(A_y^2)]=o(1).
\tag{13}
\]
Under uniform \(y\) the expected excess \(r-s_y\) is \(r(r-1)/(M+r-1)=o(n)\) by the elementary weak-composition count. Thus one may restrict to \(r-s_y\le\epsilon_n n\) for deterministic \(\epsilon_n\downarrow0\), at cost \(o(1)\) since \(\mathbb E_U Q_y=1\).

For fixed directions \(v,w\) put \(t=|\langle v,w\rangle|^2\). On these good compositions,
\[
\mathbb E_U L_y(v)L_y(w)
\le \exp(o(n))(1+t)^r                   \tag{14}
\]
uniformly in the directions. Here are details of the estimate. Take orthonormal coordinates on their span, extended to two coordinates if necessary, and use the \(s_y\)-by-2 Haar block \(Z\) of the observed rows. Its density is proportional to \(\det(I-Z^*Z)^{M-s_y-2}\) on \(Z^*Z<I\) with constant \(\pi^{-2s_y}\prod_{j=1}^2 \Gamma(M-j+1)/\Gamma(M-j+1-s_y)\). This follows by revealing the first column on the sphere and then the second on its orthogonal complement. For the second block column the compressed projector is \(I-z_1z_1^*\) with determinant \(1-\|z_1\|^2\), giving the stated determinant by the Schur complement. For all large \(n\) the exponent \(m=M-s_y-2\) is positive. Bounding the determinant power by \(\exp(-m\operatorname{Tr} Z^*Z)\) dominates this measure by the independent complex Gaussian law of variance \(1/m\) times \((M/m)^{2s_y}=\exp(O(n^2/M))\). Rescaling the prefactor costs \(((M)_r/m^r)^2=\exp(O(n^2/M))\).

For a standard Gaussian row \(g\), the normalized mixed moment \(\mathbb E|gv|^{2b}|gw|^{2b}/(b!)^2\) is \(\sum_{a=0}^b\binom ba^2 t^a\) by Gaussian pairing. It is \(1+t\) for \(b=1\), and at most \(4^b\) otherwise. At most \(2(r-s_y)=o(n)\) particles belong to nonsingletons. This proves (14).

For independent \(v,w\) from \(\nu\), \(t\) has density \((n-1)(1-t)^{n-2}\). For any fixed \(\eta>0\), (14) integrated over \(t\ge\eta\) is exponentially small, since \((1+t)^{n-1}(1-t)^{n-2}\le2(1-\eta^2)^{n-2}\) there. In (13) the double integral for the overlap is divided by \(Q_y\). Restrict to \(Q_y\ge e^{-c_\eta n}\) with \(c_\eta>0\) smaller than the exponential decay rate. The discarded contribution is at most \(e^{-c_\eta n}\) since \(\operatorname{Tr}(A_y^2)\le1\). On \(t<\eta\) the contribution is at most \(\eta\mathbb E Q_y\). Send \(\eta\) to zero. This proves (13).

\Needspace{6\baselineskip}
\subsection*{Completing the ideal law}\label{b9}

For fresh \(i\), \(Q_x=(M+r)Q_y\,u_i A_y u_i^*\) with \(u_i\) the fresh row. Its conditional variance is at most
\[
(M+r)^2 Q_y^2\operatorname{Tr}(A_y^2)/[d(d+1)]
\]
by the complex spherical second moment, because compression cannot increase the Hilbert--Schmidt norm. Thus by Cauchy--Schwarz with weight \(Q_y\) and (13), \(\mathbb E[1_{\rm fresh}|Q_x-C_y|]=o(1)\). By (12), in mean on fresh labels the pair \((P_x,Q_x)\) is within \(o(1)\) in absolute error of \((Q_y E_d,Q_y)\). The weighted contribution of nonfresh labels to either law is \(O(n/M)\).

Take a Lipschitz function \(f\) on \([0,\infty)\) constant outside a compact interval. The function \(b f(a/b)\), extended by zero at \(b=0\), is Lipschitz on the nonnegative quadrant, by its bounded partial derivatives away from the boundary. Integrating over uniform \(x\) gives
\[
\mathbb E_U\sum_x q_n(x) f(p_n(x)/q_n(x))
\longrightarrow\int_0^\infty f(t)e^{-t}\,dt, \tag{15}
\]
since the fresh variable \(E_d\) has the required conditional limiting law, \(d\ge M-n+1\to\infty\), \(a_y=1-o(1)\) uniformly, and \(\mathbb E Q_y=1\). For \(M/n\to c<\infty\) the same conclusion follows from (3) and (11) of \hyperref[partII]{Part II} by uniform integrability, or directly from (13)--(15) there without the lognormal identification. Every mode sequence has a subsequence with a limit of the ratio in \([1,\infty]\).

The statistic inside (15) is uniformly Lipschitz in \(U\) for the Hilbert--Schmidt metric. For a Hermitian infinitesimal generator \(J\), the sum of the absolute derivatives of all outcome probabilities is bounded by twice the square root of the variance of its second quantization in the input state, by Cauchy--Schwarz after subtracting the phase. In the all-singleton input that variance is at most \(2\|J\|_{HS}^2\) since all distinct single-particle transfers go to orthogonal occupations and have squared occupation factors at most two. Input rotation and averaging give the same derivative bound for \(q_n\), which is the average of the ideal law under rotations of the occupied input space. The unitary Poincaré inequality~\cite{ref1} gives variance \(O_f(1/M)\) for the statistic. A countable determining class yields convergence in probability. Use \(f(t)=(1-t)_+\) for the distance \(1/e\). The \(p_n\)-weighted conclusion follows by size bias and truncation, since the first moment is exactly one and the limiting first moment is also one. Almost surely \(q_n\) has full support. This proves Theorem 2.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.6.\enspace Two uniform noise laws and computational meaning}{I.6. Two uniform noise laws and computational meaning}}\label{b10}

Under independent uniform loss with probability \(\epsilon\) per photon, use a common binomial draw of the survivor count. The sectors are disjoint, so (1) and (2) give, uniformly for \(M\ge n\) and \(0\le\epsilon\le1\),
\[
d_{\rm TV}(p^{\rm loss},q^{\rm loss})=
\frac{(1-\epsilon)^n}{e}+o_{\mathbb P}(1). \tag{16}
\]
The critical mean loss \(n\epsilon\to a\) gives \(e^{-1-a}\). Any diverging mean loss suffices. If exactly one is lost there is no remaining ideal sector.

\par\Needspace{6\baselineskip}\place{A-single221}
For an unobserved independent unitary Brownian increment on each run, with generator \(\Delta/(2M)\) as in \S7 of \hyperref[partII]{Part II}, put \(\theta=tn(M+n-1)/M\). Every photon is measured. The exact count semigroup in (18)--(19) of that proof and Theorems 1--2 give
\[
d_{\rm TV}(p^{\rm heat}_t,q^{\rm heat}_t)
= e^{-1-\theta}+o_{\mathbb P}(1)             \tag{17}
\]
uniformly for \(M\ge n,\ t\ge0\). Indeed every nonzero Poisson term factors through a deletion and is then contractive. The comparison here also undergoes the classical count evolution. For \(\theta\to\infty\) it provides vanishing error without loss. The estimate holds for averaged noise that is freshly sampled on each run.

\smallheading{Precision.}
The basic sampler takes \(O(Mn)\) arithmetic operations plus categorical sampling. For a finite input, suppose the active columns are supplied to operator norm error \(O(\xi/n)\), \(0<\xi<1/4\). One can sample the comparison to additional total variation \(O(\xi)\) with bit cost polynomial in \(M,n,\log(1/\xi)\) and the input length. For example generate each unnormalized complex Gaussian as \(\sqrt{-\log u}\exp(2\pi i v)\) using independent uniforms. Couple with dyadic midpoints of mesh \(2^{-b}\). Outside probability \(O(\xi)\) all \(u\)'s exceed \(\xi/(4n)\) and the norm of the entire vector exceeds \(\xi\), by the one-coordinate exponential law. The inequalities \(|\sqrt{s}-\sqrt{t}|\le\sqrt{|s-t|}\) and the mean value bound for \(\log\) show that \(b=C\lceil\log_2(Mn/\xi)\rceil\) suffices for Euclidean direction error \(O(\xi/n)\), including evaluation of elementary functions and normalization to the corresponding absolute precision. These elementary functions can be evaluated by binary range reduction and convergent series, and square roots by bisection. Normalize the output vector again. The total variation of squared-modulus probabilities for two unit vectors is at most their Euclidean distance by Cauchy--Schwarz. Rounding the cumulative distribution with the same order of extra bits costs \(O(\xi/n)\) per draw. Couple the \(k\) draws. This proves the accuracy claim.

The heat comparison can be sampled by a Poisson number of deletions followed by replacements, each pair performed consecutively, with replacement probability \((y_i+1)/(M+n-1)\). For very large \(t\) the order-\(h\) eigenvalue in Part II is at most \(e^{-t}\) for \(h\ge1\). The initial squared norm relative to uniform counts is at most \(D_{M,n}\). One can thus use uniform compositions once \(t\ge \log(D_{M,n}/\xi)\). Below this time \(\theta\) is polynomially bounded. Truncating the Poisson law at \(O(1+\theta+\log(1/\xi))\) by its exponential moment and evaluating its finite probabilities with sufficient guard bits has polynomial cost.

\smallheading{Scope.}
Theorems (1) and (2) refer to total variation at a size-dependent accuracy, averaged over Haar circuits or with probability tending to one over them. The hidden lost label is essential to the specified experiment. A requested accuracy much smaller than (1), pointwise accuracy after selecting an exceptional outcome, and arbitrary fixed interferometers are separate questions. In particular the polynomial dependence on \(1/\varepsilon\) for arbitrarily requested simulation error in the hardness reduction of Aaronson and Brod~\cite{ref2} cannot be inferred from (1). The fixed-fraction simulation theorems of Go and Jeong~\cite{ref3} and Lim~\cite{ref4} have different error and loss quantifiers.

\Needspace{10\baselineskip}\section*{Part II. Fluctuations at a fixed mode ratio}\label{partII}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.1.\enspace The experiment and the claim}{II.1. The experiment and the claim}}\label{b12}

An interferometer \(U\in U(M)\) is drawn from Haar measure. There is one photon in each of the first \(N\le M\) input modes. Exactly \(k=N-L\) survive, with the lost subset uniform and unobserved. Equivalently one may delete \(L\) uniformly chosen particles from the ideal counts. The circuit is given to the classical sampler. The requested output is the entire photon count vector, \emph{including collisions}. Denote its exact law by \(p_{U,k}\).

Consider the following classical distribution \(q_{U,k}\).

\itemline{1.}
Draw a uniform complex unit vector \(v\) on the first \(N\) input modes by normalizing independent proper complex Gaussians.
\itemline{2.}
Form \(z=Uv\).
\itemline{3.}
Conditional on this one \(z\), draw \(k\) independent mode labels with probabilities \(|z_i|^2\), and return the counts.

The same random direction is shared by every photon in one sample. This distribution can be sampled with one matrix-vector product and \(k\) categorical draws. The scheme does not require evaluating a permanent. Its use as an approximation is justified below.

\par\Needspace{6\baselineskip}\place{One-lost19}
\par\Needspace{5\baselineskip}\startresult{Theorem 1 (single loss)}
For \(N\le M\le C N\) and every \(1\le L\le N\),
\[
\mathbb E_U d_{\rm TV}(p_{U,N-L},q_{U,N-L})^2
\le C_1(C)/N .                           \tag{1}
\]
In particular \emph{one unobserved photon loss suffices for vanishing total variation error} in this regime. If \(M=N\), the comparison law is exactly uniform on all weak compositions of the surviving count.
\end{statement}

\par\Needspace{5\baselineskip}\startresult{Theorem 2 (arbitrary mode counts)}
Uniformly over \(M\ge N\), for \(1\le L\le N\),
\[
\mathbb E_U d_{\rm TV}(p_{U,N-L},q_{U,N-L})^2
\le C_2\,N^2/L^3.                      \tag{2}
\]
Thus \(L/N^{2/3}\to\infty\) suffices even for arbitrarily many vacuum inputs. The sharper finite sum (7) below covers intermediate mode counts. For example if \(M=o(N^{4/3})\), a sufficient condition is a positive loss count together with \((L+N^2/M)/N^{2/3}\to\infty\) and suppression of the upper endpoint in (7). We give explicit endpoint bounds below.
\end{statement}

\par\Needspace{5\baselineskip}\startresult{Theorem 3 (the ideal output law)}
If \(M/N\to c\in[1,\infty)\) and \(k=N\), put \(D=\binom{M+N-1}N\) and let \(x\) be uniform over all \(D\) configurations, independently of \(U\). Write \(X=Dp_{U,N}(x)\) and \(Q=Dq_{U,N}(x)\). Then
\[
\mathord{(Q,X/Q)\ \Longrightarrow\
\left(\exp(G-w/2),E\right),\qquad
w=\log\frac{c+1}{2},}                             \tag{3}
\]
where \(G\) is normal with variance \(w\) and mean zero and \(E\) is an independent mean-one exponential. At \(c=1\) read the first coordinate as one. The same weak convergence holds for the empirical distribution over all outputs of one circuit, in probability over \(U\). In particular
\[
d_{\rm TV}(p_{U,N},q_{U,N})\longrightarrow 1/e
\quad\text{in probability}.             \tag{4}
\]
For \(k=N-L,\ 1\le L=o(N)\), the limiting normalized output probability instead has law \(\exp(G-w/2)\) without the independent exponential. Thus this particular classical simulation has a sharp transition from a constant discrepancy to a vanishing one at the first lost photon.
\end{statement}

For the original ideal experiment \(p_{U,N}(x)=|\operatorname{per}U_{x,[N]}|^2/\prod_i x_i!\), where \(U_{x,[N]}\) repeats output row \(i\) exactly \(x_i\) times. The law is over this precisely specified matrix ensemble. It includes typical collisions. It gives no distributional assertion about independent-entry square Gaussian permanents.

\smallheading{Relation to the literature.}
The exact linear-regime second moment for the pure input is due to Mhiri, Thomas, Monbroussou, Chabaud, Holmes and Kashefi, Theorem 2, equation (44)~\cite{ref5}. The proof uses this scalar result and the harmonic decomposition and reduction formulas in Lim, Appendix B, equations (B.11)--(B.16)~\cite{ref4}. Go and Jeong~\cite{ref3} and Lim~\cite{ref4} give efficient approximation in regimes with a fixed loss fraction and tunable precision. Here (1) and (2) give explicit error guarantees as functions of size with a vanishing fraction lost. They do not give an arbitrary-accuracy approximation scheme with one lost photon. Equation (4) describes the error of the specified sampler. It is not a lower bound on the error of all classical algorithms.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.2.\enspace The two inputs and the signed difference}{II.2. The two inputs and the signed difference}}\label{b13}

Write \(D_{a,b}=\binom{a+b-1}b\). Embed the active symmetric tensor spaces into the full \(M\) modes. Before \(U\), the two mixed input densities on the \(k\)-particle sector are
\[
\rho_k=\binom Nk^{-1}\sum_{|I|=k}|1_I\rangle\langle 1_I|,
\qquad \sigma_k=\frac{I_{\operatorname{Sym}^k\mathbb C^N}}{D_{N,k}} .
\]
The first is the normalized particle reduction of the input. The second is the integral of \(|v^{\otimes k}\rangle\langle v^{\otimes k}|\) over the uniform unit vector by unitary invariance and irreducibility. Its measurement is precisely the sampler above. The lower reductions are the same families with \(k\) replaced by \(h\). Equivalently, \(\sigma_k\) is the average of \(\rho_k\) over a unitary on the active input modes. For the scaled probabilities this gives
\[
\mathbb E[X\mid P,x]=Q,\qquad
P=U I_{[N]}U^*                                \tag{5}
\]
at every \(k\), using the appropriate dimension in \(X,Q\).

The key cancellation is at every order in the signed operator \(\Delta_k=\rho_k-\sigma_k\). Its reduction \(\Delta_h\) satisfies
\[
\|\Delta_h\|_{HS}^2=
\frac1{\binom Nh}-\frac1{D_{N,h}} .            \tag{6}
\]
In particular orders zero and one vanish exactly.

For clarity, here is the precise imported operator identity. If \(A_k\) is an operator on the \(k\)-boson space, let \(A_h\) be its normalized particle reduction (the linear trace-preserving map) and \(A_h^{[h]}\) its orthogonal component of highest correlation order \(h\). The conjugation action on operators splits without multiplicity into highest weights \((j,0,\ldots,0,-j)\), \(0\le j\le k\). Write \(W_j(A_k)\) for the Haar mean squared \(L^2\) norm of the corresponding diagonal, scaled by \(D_{M,k}\) relative to the uniform count law. Orthogonality and particle reduction give
\[
W_h(A_k)=\binom kh\, a_{M,k,h}\|A_h^{[h]}\|_{HS}^2,\qquad
a_{M,k,h}=\frac{M+h-1}{M+2h-1}
\prod_{j=0}^{h-1}\frac{M+h+j}{M+k+j}.
\]
At \(h=0\) use \(a=1\). Indeed the mean output energy at level \(h\) on the \(h\)-particle space is \(D_{M,h}/(D_{M,h}+D_{M,h-1})\) times the squared highest-component norm by (B.12). Dividing by the squared reduction scalar in (B.16) gives this formula. These are identities of quadratic forms on operators, so they apply directly to a difference of densities. In particular the use here does not require positivity of that difference.

Bounding the highest component by the whole norm and applying (6) gives the finite inequality
\[
\mathord{\displaystyle
4\mathbb E_U d_{\rm TV}(p_{U,k},q_{U,k})^2
\ \le\ \mathbb E_{U,x}(X-Q)^2
\ \le\sum_{h=2}^{k}
a_{M,k,h}\frac{\binom kh}{\binom Nh}
\left(1-\frac{\binom Nh}{D_{N,h}}\right).}             \tag{7}
\]
The factor in parentheses is absent from a bound on either distribution separately.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.3.\enspace The loss scale}{II.3. The loss scale}}\label{b14}\label{One-lost90}

Use
\[
\begin{gathered}
\frac{\binom kh}{\binom Nh}\le (k/N)^h,\\
1-\frac{\binom Nh}{D_{N,h}}
=1-\prod_{j=0}^{h-1}\left(1-\frac{2j}{N+j}\right)
\le h(h-1)/N,\qquad
a_{M,k,h}\le e^{-h(k-h)/(M+2k)} .
\end{gathered}
\]
The first two estimates, with \(a\le1\), give (2) by summing the geometric second factorial moment. They also imply the bound \(O(1/N)\) if \(k<N/2\). For \(k\ge N/2\) and \(h\le k/2\) the sum in (7) is at most
\[
\frac{C}{N}\left(\frac{L}{N}+\frac{N}{M}\right)^{-3}.
\]
For \(h>k/2\) put \(r=k-h\). The subset factor is
\(\binom{N-h}{L}/\binom NL\le((r+L)/N)^L\).
When \(M\le C N\) the remaining exponential is at most \(e^{-c_C r}\), and the subset factor is bounded by
\[
\frac{r+L}{N}\,(3/4)^{L-1}
\]
since \(h>k/2\ge N/4\). The sum is therefore \(O_C(1/N)\). This proves (1). For arbitrary \(M\ge N\), summing \(e^{-c rN/M}\) and \(r e^{-c rN/M}\) gives the upper-end bound
\[
C(3/4)^{L-1}\left(\frac{M^2}{N^3}
+\frac{LM}{N^2}\right).
\]
In particular (1) with an \(o(1)\) right side extends to \emph{every \(M=o(N^{4/3})\)} for a single loss, with further deletion also contractive. When \(k=0,1\) the comparison is exact.

At uniform independent loss probability \(\epsilon_N\) use the same binomial draw for the retained count in both laws. The disjoint output sectors make their total variation the binomially weighted sum of the fixed-count distances. In the linear regime Theorems 1 and 3 give, in probability and in mean,
\[
d_{\rm TV}(p^{\rm loss}_U,q^{\rm loss}_U)
= (1-\epsilon_N)^N/e +o(1).             \tag{8}
\]
This includes any sequence with mean number lost tending to infinity, however slowly, and the critical window \(N\epsilon_N\to t\), where the limit is \(e^{-t-1}\). The approximation errors in (1), (2) include no cost of selecting the count, since the number of survivors is independent of the interferometer.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.4.\enspace Why the second moment splits exactly in half}{II.4. Why the second moment splits exactly in half}}\label{b15}

We first identify the comparison distribution in the linear regime. More generally let \(M/N\to c\in[1,\infty)\), \(k/N\to t\in(0,1]\), \(p_0=N/M,\ \lambda=k/M\), and use limits of these last two parameters when writing limiting constants. Put
\[
r=\frac{\lambda(1-p_0)}{p_0(1+\lambda)},\qquad
w=-\log(1-r).
\]
Here \(r<1\). At \(t=1\) we have \(r=(c-1)/(c+1)\). We claim
\[
W_j(\sigma_k)\longrightarrow r^j,\qquad
\mathbb E Q^2\longrightarrow (1-r)^{-1}.                  \tag{9}
\]

For fixed \(h\) the exact identity for the purity of the comparison reduction is
\[
\frac{D_{M,h}}{D_{N,h}}=
\sum_{j=0}^h (D_{M,j}+D_{M,j-1})
\frac{\binom h j}{\binom k j}
\frac{(M+k)^{\overline j}}{(M+h)^{\overline j}}\,
W_j(\sigma_k),                                          \tag{10}
\]
where \(D_{M,-1}=0\) and the overline denotes a rising factorial. Indeed at level \(h\) use the squared norm of each component from (B.12), then reduce from \(k\) to \(h\) by (B.15). The left side tends to \(p_0^{-h}\); the coefficient of \(W_j\) tends to \(\binom h j((1+\lambda)/\lambda)^j\). The unique triangular solution is \(r^j\) by the binomial theorem. To sum these limits, for \(j\le k/2\) use
\[
W_j(\sigma_k)\le a_{M,k,j}\binom kj/D_{N,j}\le e^{-c'j}.
\]
For \(j>k/2\), the bound \(\binom kj/D_{N,j}\le\prod_{i<j}(N-i)/(N+i)\) is exponentially small in \(N\). Thus even \(\sum j W_j(\sigma_k)\) is bounded.

At \(k=N\) import the ideal collision asymptotic \(\mathbb E X^2\to c+1\) from Mhiri et al., (44)~\cite{ref5}. Their statement for fixed ratio also extends to \(M/N\to c\) directly from their integral (45). With \(f(\theta)=\cos^{N+M-2}\theta\) and \(b=N+1\), integrate \(\int f\sin b\theta\) by parts twice. The boundary term is \(1/b\), and the remainder is at most \(\|f''\|_1/b^2=O(\sqrt{N+M}/b^2)\) since \(|f'|\) has one peak of that order. Multiplication by \(N+M-1\) proves the assertion. Consequently the comparison takes exactly half of the limiting squared norm,
\[
\mathbb E X^2\to 2e^w,\qquad
\mathbb E XQ=\mathbb E Q^2\to e^w.             \tag{11}
\]
Equation (5) alone would not identify the residual distribution.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.5.\enspace The random scale is lognormal}{II.5. The random scale is lognormal}}\label{b16}

The following proof identifies the hidden scale on the same measured frame. With \(x\) uniform over compositions of \(k\) into \(M\) parts, set
\[
A=\operatorname{diag}(x_i-\lambda),\qquad B=P-p_0 I,
\qquad T_j=\operatorname{Tr}((AB)^j).
\]
The \(T_j\) are real by cyclicity and reversal. Write \(a=\lambda(1+\lambda),\ b=p_0(1-p_0)\). In formulas for limits we use the limiting values. Assume for the moment \(c>1\). We show the following paired central limit theorem for each fixed list of \(j\)'s,
\[
\begin{array}{c|c}
\text{measure}&\text{limit of }T_j\\ \hline
d\mathbb P & Z_j\\
Q\,d\mathbb P & Z_j+((1-p_0)\lambda)^j
\end{array}
\quad Z_j\ \text{independent},\quad Z_j\sim N(0,j(ab)^j).        \tag{12}
\]
Both laws have the same marginal distribution of \(x\) by Haar invariance. Its empirical moments converge in probability to those of a geometric variable of mean \(\lambda\). For fixed nonnegative orders \(r_i\) the joint descending factorial moments at distinct coordinates equal
\(\prod r_i!\,(k)_{\downarrow\sum r_i}/(M)^{\overline{\sum r_i}}\) by counting compositions. These give the moment assertion by the variance test. Also the maximum count is \(O(\log M)\) with high probability by the geometric tail bound \(\Pr(x_i\ge h)=(k)_{\downarrow h}/(k+M-1)_{\downarrow h}\). We can work conditionally along any deterministic sequence of typical \(x\)'s satisfying these moment limits and maximum bound, by the subsequence principle.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{II.5.1.\enspace The centered Haar trace calculation}{II.5.1. The centered Haar trace calculation}}\label{b17}

Here is a short proof of the first line of (12), spelling out the special case of Mingo, \'Sniady and Speicher's unitary second-order freeness~\cite{ref6} that is needed. Let \(B=U B_0 U^*\) with deterministic diagonal centered \(B_0\). In a product of traces of total degree \(d\) let \(\pi\) have one cycle per trace. Unitary integration gives terms indexed by \(\alpha,\beta\in S_d\),
\[
{\rm Wg}_M(\alpha^{-1}\beta)
\operatorname{Tr}_{\pi\alpha}(A)
\operatorname{Tr}_{\beta}(B_0),
\]
where \(\operatorname{Tr}_\sigma(C)\) is the product of the ordinary power traces for the cycles of \(\sigma\). This follows by expanding the \(d\) matrix entries of \(U\) and their conjugates. The integration matrix is the inverse of the permutation Gram matrix \(M^{\#(\alpha^{-1}\beta)}\) by projection onto the invariant tensors. For fixed \(d\), factoring out \(M^d\) leaves the identity plus \(O_d(M^{-1})\). Thus the diagonal inverse entries are \(M^{-d}(1+o(1))\) and the others \(O_d(M^{-d-1})\).

Centering kills every singleton in either trace permutation. Each can therefore have at most \(d/2\) cycles, with power traces \(O_d(M)\). The leading terms require \(\alpha=\beta\), with \(\alpha\) and \(\pi\alpha\) both fixed-point-free involutions. The union of these two matchings is a disjoint collection of alternating even cycles, allowing a doubled edge. Their product \(\pi\) has a pair of reversed equal-length cycles on each component. Conversely every pairing of two length-\(j\) cycles gives \(j\) choices, contributing \(j(ab)^j\). This is exactly the joint Gaussian moment formula. The same argument works with a rank \(N-1\) projection centered at its own trace fraction.

We also use its first-order consequence. The normalized trace of every reduced alternating word of centered polynomials in \(A\) and \(B\) tends to zero in probability. For cyclically alternating words the same permutation bounds give bounded second moments for the unnormalized trace, with the different centered factors in each cycle. If the two end factors are in the same algebra, cyclically combine them, separate the scalar part and use induction. In particular reduced words with different alternating sequences of algebras are orthogonal for the limiting trace inner product. This last assertion follows by multiplying one reversed word by the other and successively separating scalars at the join.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{II.5.2.\enspace The tilted measure plants one line}{II.5.2. The tilted measure plants one line}}\label{b18}

Under the comparison experiment the sampled direction \(\phi=Uv\) is marginally uniform on the full sphere. Given it, \(P\) is a uniform rank \(N\) projection containing \(\phi\). After observing \(x\), the squared coordinates of \(\phi\) have the Dirichlet parameters \(1+x_i\) with independent uniform phases by the multinomial likelihood.

To realize this conditional projection draw a Haar rank \(N-1\) projection \(P_0\) independently of \(\phi\) given \(x\), and put
\[
v_0=\frac{(I-P_0)\phi}{\|(I-P_0)\phi\|},\qquad
P=P_0+v_0v_0^* .
\]
The enlarged plane contains \(\phi\) and its law is invariant under every unitary fixing \(\phi\), proving the representation. Write \(B'=P_0-p_0I\). Replacing \(p_0\) by \((N-1)/M\) in the trace limit changes it by \(o_{\mathbb P}(1)\). The linear correction is a constant times the normalized trace of \(A(B'A)^{j-1}\), a centered reduced word in the limit, and higher corrections vanish by the norm bound on \(A\).

For bounded-degree matrix words \(K\) in \(A,P_0\),
\[
\phi^* K\phi
=\frac1M\operatorname{Tr}\!\left[
\left(I+\frac A{1+\lambda}\right)K\right]
+o_{\mathbb P}(1).
\]
Indeed the Dirichlet and phase second moments give mean square error \(O(\|K\|^2/(M+k+1))\), and the operator norms here grow at most as powers of \(\log M\). In particular \(\|(I-P_0)\phi\|^2\to1-p_0\). Let \(C=I-P_0\). Cyclically moving the end factors gives
\[
v_0^* A(B'A)^{j-1} v_0
=\frac{\operatorname{Tr}[
C(I+A/(1+\lambda))C\, A(B'A)^{j-1}]}
{M(1-p_0)}+o_{\mathbb P}(1).
\]
For \(j\ge2\) the second word has \(j\) centered \(A\) factors, alternating with centered \(B'\) factors. The first word is a sum of reduced words with at most one \(A\). The orthogonality just proved gives zero in the limit. For \(j=1\) only the coefficient of \(A\) alone contributes, giving \((1-p_0)a/(1+\lambda)=(1-p_0)\lambda\).

Expand the trace with \(B=B'+v_0v_0^*\). Each nonempty selection of rank-one factors cuts the cycle into the scalar expressions above. Only choosing every factor survives. This proves the second line of (12).

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{II.5.3.\enspace Identification by an exact second moment}{II.5.3. Identification by an exact second moment}}\label{b19}

Let \(m_j=((1-p_0)\lambda)^j,\ s_j^2=j(ab)^j\). For any joint subsequential limit \(Q_*,(Z_j)\), (9) ensures uniform integrability of \(Q\). The two laws in (12) give
\[
\mathbb E[Q_*\mid Z_1,\ldots,Z_J]
=\exp\left(\sum_{j\le J}\frac{m_j Z_j}{s_j^2}
-\frac12\sum_{j\le J}\frac{m_j^2}{s_j^2}\right).
\]
Now \(m_j^2/s_j^2=r^j/j\), so the variance sum is \(w\). The infinite conditional mean is lognormal with second moment \(e^w\). Fatou's bound from (9) gives \(\mathbb E Q_*^2\le e^w\). Equality in conditional Cauchy--Schwarz forces \(Q_*\) to be exactly that lognormal variable. In particular \(Q^2\) is uniformly integrable, by convergence of its expectations. At \(c=1\) the same conclusion with \(Q\to1\) in mean square follows from (9) alone. The proof used a first tilt and one second moment, with no attempt to determine a lognormal distribution by its moments.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.6.\enspace The independent exponential comes from one fresh row}{II.6. The independent exponential comes from one fresh row}}\label{b20}

Now \(k=N\). A uniform configuration \(x\) has both a positive fraction of empty modes and a positive fraction of modes occupied by just one photon, with probability tending to one. Indeed one- and two-coordinate marginals converge to independent geometric laws by the factorial moment computation above, or by counting compositions. Take a good set on which both counts exceed \(\epsilon M\) for a suitably small fixed \(\epsilon>0\).

Given such an \(x\), choose \(i\) uniformly among its singly occupied modes and reveal all the rows of \(U\) corresponding to occupied modes except \(i\). Denote this information, including \(x,i\), by \(\mathcal H\). The remaining row \(i\) is uniform on the unit sphere of a space of dimension \(d=1+\#\{\text{empty modes}\}\). The pure amplitude is \emph{linear in this row}, including when other rows are repeated. Thus, with \(Y=\mathbb E[X\mid\mathcal H]\), one has the exact conditional identity
\[
X=Y E_d,\qquad E_d\sim d\,{\rm Beta}(1,d-1)
\quad\text{conditionally on }\mathcal H.
\tag{13}
\]
The conditional law of \(E_d\) depends on \(x\) only through \(d\), and \(\mathbb E E_d^2=2d/(d+1)\). At a zero conditional norm use an auxiliary variable of this law. Set \(Y=0\) on the bad set. By (11),
\[
\limsup\mathbb E Y^2\le e^w.               \tag{14}
\]

We claim that \(Q_0=1_{\rm good}\mathbb E[Q\mid\mathcal H]\) satisfies \(\|Q_0-Q\|_2\to0\). The bad set costs \(o(1)\) by uniform integrability of \(Q^2\). On the good set the fresh-row conditional Poincaré inequality bounds the conditional variance by a constant times \(1/d\) times the mean squared gradient under rotations of the unrevealed rows. Equivalently use the Haar Poincaré estimate following from Meckes and Meckes, Theorem 15~\cite{ref1} on \(U(d)\) with the Hilbert--Schmidt metric. For a given \(x\), \(Q\) is independent of all empty rows and invariant under individual row phases. The only directions contributing to this gradient mix \(i\) with one empty row. For different eligible \(i\) these directions belong to disjoint parts of an orthonormal basis of the full tangent space. Averaging the choice of \(i\) gives an additional factor \(1/\#\{\text{singletons}\}\). Hence
\[
\mathbb E[1_{\rm good}(Q-Q_0)^2]
\le O_\epsilon(M^{-2})\,\mathbb E\|\nabla_U Q\|^2
=O_\epsilon(1/M).                                  \tag{15}
\]
For the last equality, the order \(h\) matrix coefficients have Laplacian eigenvalue \(2h(M+h-1)\) for the negative Laplacian. The quadratic Casimir is \(\sum_i \mu_i(\mu_i+M+1-2i)\) at weight \(\mu=(h,0,\ldots,0,-h)\), as follows by applying the diagonal squares and each pair of opposite matrix units to a highest vector. Integration by parts and \S4 now bound the energy by \(O(M)\).

Since \(\mathbb E Y Q_0=\mathbb E X Q_0=\mathbb E XQ+o(1)\), equations (11), (14) and (15) imply
\[
\mathbb E(Y-Q_0)^2\to0 .
\]
The whole conditional scale is therefore identified. Formula (13) gives a unit exponential asymptotically independent of \(Q_0\), by conditional integration of bounded continuous tests as \(d\to\infty\). Replacing \(Q_0,Y\) by \(Q\) in the joint limit is justified by the mean square bounds and strict positivity of its limiting lognormal law. This proves (3).

For a \emph{single typical circuit} take a smooth bounded test \(f(X,Q)\) of bounded gradient and average over the uniform \(x\). For any Hermitian \(J\), the variance of its second quantization in the input \(|1,\ldots,1,0,\ldots,0\rangle\) is at most \(2\|J\|_{HS}^2\). The diagonal part is scalar on the input and each allowed transfer has amplitude \(\sqrt{n_j(n_i+1)}J_{ij}\) in an orthogonal output, with \(n_i\le1\). Thus the total absolute derivative of the output probability array along \(U e^{itJ}\) is at most \(2\sqrt2\|J\|_{HS}\), by subtracting the common phase and using Cauchy--Schwarz. The same bound holds for the comparison array by averaging over input rotations. The gradient of the empirical test is uniformly bounded, so its variance over Haar circuits is \(O_f(1/M)\). A countable determining class and the positive limiting \(Q\) prove the stated joint weak convergence in probability. Linear-growth tests follow by truncation using (11). In particular
\[
\frac1{2D}\sum_x|X_x-Q_x|\to
\tfrac12\mathbb E[\exp(G-w/2)|E-1|]=1/e .
\]
The same reasoning for \(k<N\) uses a mixture of subsets of single-photon inputs for both derivative bounds. If \(k/N\to1\) and at least one photon is unobserved, (7), (9) and \S5 give the claimed remaining lognormal law. More generally if \(k/N\to t\in(0,1)\), the surviving lognormal has the \(w\) of \S4. This finishes Theorems 1--3.

A consequence in the ideal case is exact asymptotic anticoncentration at every fixed threshold \(s>0\). The fraction of outputs with \(X_x>s\) converges in probability to
\(\mathbb E\exp[-s\exp(-G+w/2)]\).
At \(c=1\) this is \(e^{-s}\). At any finite \(c\), the coherent family and the comparison have the same asymptotic linear cross term \(\mathbb E XQ=\mathbb E Q^2\to(c+1)/2\), while their total variation remains \(1/e\). These statements concern a typical Haar mode transformation, without an assertion of independent amplitudes across configurations.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.7.\enspace Keeping every photon and adding unitary noise}{II.7. Keeping every photon and adding unitary noise}}\label{b21}

There is a second experiment with an exact noise transition and no particle loss. Fix the intended \(U\). Immediately before measurement, apply an independent unitary Brownian increment \(B_t\), resampled on every run and unobserved. The generator on the mode group is \(\Delta_{U(M)}/(2M)\) with the Hilbert--Schmidt metric. This convention gives \(\mathbb E B_t=e^{-t/2}I\). Write \(p_{U,t}^{\rm heat}=\mathbb E_{B_t}p_{B_t U,N}\), and define \(q_{U,t}^{\rm heat}\) analogously.

\par\Needspace{6\baselineskip}\place{One-lost277}
\par\Needspace{5\baselineskip}\startresult{Theorem 4 (unitary noise at the inverse-particle scale)}
Let
\[
\theta=\frac{N(M+N-1)}{M}\,t.
\]
For \(M/N\to c<\infty\), uniformly in \(t\ge0\),
\[
d_{\rm TV}(p_{U,t}^{\rm heat},q_{U,t}^{\rm heat})
=e^{-\theta}/e+o_{\mathbb P}(1).                      \tag{16}
\]
When \(t\to0\), the same estimate holds with the original comparison \(q_{U,N}\) in place of \(q_{U,t}^{\rm heat}\). In particular for \emph{every} \(t=o(1)\) with \(Nt\to\infty\), all photons may be detected and the three-step classical sampler of \S1 has vanishing error for the entire noisy distribution. At \(t\sim s/N\) the limiting distance to it is \(e^{-1-(1+1/c)s}\). Moreover for \(t\to0\),
\[
d_{\rm TV}(p_{U,t}^{\rm heat},
e^{-\theta}p_{U,N}+(1-e^{-\theta})q_{U,N})=o_{\mathbb P}(1).
\tag{17}
\]
This describes the output distribution after averaging the unknown increment. A fixed miscalibration held constant across all trials is a different experiment.
\end{statement}

\par\Needspace{6\baselineskip}\place{One-lost294}
\par\noindent\textit{Proof.}\enspace 
Define \(K\) to be the following channel on count arrays. Delete one uniformly chosen particle, obtaining \(y\), then add one to mode \(i\) with probability \((y_i+1)/(M+N-1)\). The second step is exactly the reverse conditional kernel under the uniform count law. It is also the conditional prediction for another sample from a uniform complex direction after observing \(y\).

For any initial density on the \(N\)-particle sector, the distribution of counts under Brownian evolution is exactly the Markov evolution
\[
p_t=e^{-\theta}\sum_{m\ge0}
\frac{\theta^m}{m!}\,p_0K^m .                \tag{18}
\]
Indeed take an orthonormal real basis \(H_a\) of Hermitian matrices. The generator on observables is \(-\sum_a[\widehat H_a,[\widehat H_a,\cdot]]/(2M)\). The diagonal subalgebra is invariant by phase covariance. In the number basis, the cosine and sine generators of the pair \(i,j\) together give rate \(x_j(x_i+1)/M\) for a jump \(x\to x-e_j+e_i\), for \(i\ne j\). The diagonal generators commute with counts. This is \((N(M+N-1)/M)(K-I)\), as claimed. This derivation does not truncate the number of collisions or the size of the increment.

For \(m\ge1\), contraction of total variation gives
\[
d_{\rm TV}(p_{U,N}K^m,q_{U,N}K^m)
\le d_{\rm TV}(p_{U,N-1},q_{U,N-1}).
\]
Separating the zero-jump term in (18) therefore proves the deterministic inequality
\[
\left|d_{\rm TV}(p_{U,t}^{\rm heat},q_{U,t}^{\rm heat})
-e^{-\theta}d_{\rm TV}(p_{U,N},q_{U,N})\right|
\le (1-e^{-\theta})d_{\rm TV}(p_{U,N-1},q_{U,N-1}).    \tag{19}
\]
It proves the corresponding signed-measure bound before taking the norm as well. Apply (1) and (4). Finally the heat operator multiplies the order \(h\) coefficients of \(Q\) by \(\exp[-th(M+h-1)/M]\). The tails in \S4 bound every fixed polynomial moment of \(h\) under those weights for \(M\le C N\). Thus the mean squared scaled \(L^2\) change of \(Q\) is \(O_C(t^2)\) by \(1-e^{-z}\le z\), proving (17).

For polynomial \(\theta\) one can also sample the comparison at any time by drawing a Poisson clock and applying \(K\) to each sample. For arbitrarily large time one may replace this by uniform counts at negligible cost once \(t\) grows, since the order \(h\ge1\) factors are bounded by \(e^{-t}\) and (9) bounds the initial energy. A smaller-error algorithm for fixed nonzero \(t\) can use the heat comparison itself.

The use of Gaussian perturbations to study noise sensitivity has precedents in Kalai and Kindler~\cite{ref7} and the relation with loss and replacement in Shchesnovich~\cite{ref8}. Their independent-entry or no-collision settings differ from the exact unitary heat channel and all-configuration distance here.

\Needspace{10\baselineskip}\section*{Part III. Information about the missing photon}\label{partIII}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.1.\enspace The entire measurement on the one-hole space}{III.1. The entire measurement on the one-hole space}}\label{b23}

Let \(u_i\) be the occupation with one photon in each of \(n\) active modes except for a hole at \(i\). Let \(\mathcal K=\operatorname{span}\{u_1,\ldots,u_n\}\), \(r=n-1\). Feed any density matrix \(\rho\) on \(\mathcal K\) through a Haar \(M\)-mode interferometer, \(M\ge n\), and measure all output occupations. Write \(p_\rho\) for the resulting distribution for the given circuit. The comparison \(q=q_r\) uses the common random unit vector in the full active space, exactly as in \hyperref[partI]{argument in Part I}. A diagonal \(\rho\) describes uncertainty about the missing input. Off-diagonal entries allow coherent superpositions of missing labels.

The following claims hold for any sequences of states specified independently of \(U\). No common high-probability event for an adversarial choice of state after seeing \(U\) is asserted. Let \(E_1,E_2,\ldots\) be independent exponential random variables of mean one.

\par\Needspace{6\baselineskip}\place{How-much11}
\par\Needspace{5\baselineskip}\startresult{Theorem}
Uniformly in \(M\ge n\), for density matrices \(\rho,\tau\) on \(\mathcal K\), let \(\alpha_i\) be the eigenvalues of \(\rho\), and \(\delta_i\) those of \(\rho-\tau\). Then
\[
\begin{aligned}
d_{\rm TV}(p_\rho,q)&=\tfrac12\mathbb E_E\left|\sum_i\alpha_i(E_i-1)\right|
+o_{\mathbb P}(1),\\
d_{\rm TV}(p_\rho,p_\tau)&=\tfrac12\mathbb E_E\left|\sum_i\delta_i(E_i-1)\right|
+o_{\mathbb P}(1).
\end{aligned}                                                       \tag{1}
\]
Both errors tend to zero in mean absolute value. In particular
\[
\mathord{\quad d_{\rm TV}(p_\rho,q)\to0\text{ in probability}
\quad\Longleftrightarrow\quad \operatorname{Tr}\rho^2\to0 .\quad}   \tag{2}
\]
This identifies the role of losing the information carried by the label. One completely known missing photon and one coherent pure superposition both give limiting distance \(1/e\) from this sampler. Every pair of orthogonal pure states on the hole space gives limiting distance \(1/2\) from each other. Equal uncertainty over \(d\) labels, for fixed \(d\), gives distance \(d^d e^{-d}/d!\), obtained by integrating a gamma density. Any diverging \(d\) suffices for vanishing distance. Uniform diagonal weights alone are insufficient when the label remains coherent.
\end{statement}

In fact for any fixed \(k\) orthonormal vectors \(a_1,\ldots,a_k\) in \(\mathcal K\), let \(F_a(x)=\langle x|\operatorname{Sym}^r U|a\rangle\). Draw \(x\) from \(q\) for the given circuit and \(\zeta\) an independent uniform complex phase. Then in probability over \(U\),
\[
\left(\frac{\zeta F_{a_j}(x)}{\sqrt{q(x)}}\right)_{j=1}^k
\ \Longrightarrow\ (G_1,\ldots,G_k)              \tag{3}
\]
under these conditional draws, for independent standard proper complex normals \(G_j\). A common phase is sufficient. It has no effect on any measured probability.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.2.\enspace The rotation identity, including the crossed terms}{III.2. The rotation identity, including the crossed terms}}\label{b24}

Use the two-colour convention of \hyperref[partV]{Part V}. If the two holes agree, the overlap with the colour rotation is \(z^r\). For holes \(i\ne j\), the diagonal term is \(z^{r-1}(1+z)/2\) and the term with the two holes interchanged is \(-z^{r-1}(1-z)/2\). The sign is from the product of opposite off-diagonal entries of the two-dimensional rotation. All other matrix entries vanish by conservation of the total occupation in each mode. For a density matrix let \(D=\sum_i\rho_{ii}^2\), \(b=\operatorname{Tr}\rho^2\). The overlap in \(\rho^{\otimes2}\) is therefore
\[
D z^r+(1-D)z^{r-1}(1+z)/2-(b-D)z^{r-1}(1-z)/2
=\frac{1+b}{2}z^r+\frac{1-b}{2}z^{r-1}.                   \tag{4}
\]
Every pure state on this space has \emph{exactly} the two-copy weights of a single fixed occupation of \(r\) distinct modes, including the weights on the opposite parity.

In the argument (3)--(11) of \hyperref[partI]{Part I}, replace \((1+1/n)/2\) by \((1+b)/2\) in \(b_j\), with all other quantities unchanged. The central coefficient bound becomes \(C(\eta+b)\) and the tail upper bound increases by at most two. Thus, uniformly,
\[
\mathbb E_U d_{\rm TV}(p_\rho,q)
\le C\left(\sqrt b+n^{-1/6}(\log n)^{2/3}\right).        \tag{5}
\]

We will need a second deletion from a pure hole state \(a\). Write \(\mathcal D\) for normalized particle reduction from \(r\) to \(r-1\). For every irreducible projector \(\Pi\) of the two-copy space at degree \(r-1\) in the active \(n\) modes, \((\mathcal D^*\otimes\mathcal D^*)\Pi\) commutes with the active unitary group. By multiplicity freeness at degree \(r\), it is a linear combination of the projectors there. In particular the two-copy weights of \(\mathcal D(aa^*)\) are the same as those for \(\mathcal D(u_1u_1^*)\), by (4). The latter is the uniform one-hole mixture on \(n-1\) modes. Its same-parity weights are \((1+1/(n-1))w_j/2\) at degree \(n-2\).

Apply the single-loss estimate with degree \(r'=n-2\) and \emph{all \(n\) active modes} in the comparison. The proof there works unchanged for active dimension \(r'+2\). To check this directly, (3) uses \(D_{r'+2,d}\), (5) in Part V uses \(d_{r'+2,j}\), and in the gamma-function expansion each center moves by at most one from the earlier arguments. The uniform log errors stay \(O(\log r')\), the central errors stay \(O((1+j)/r'+j^2/(r')^2+j^4/(r')^3)\), and the symmetric difference of \(\log g_d^0\) at \(r'\) still has second derivative \(O((r')^{-2})\). The output and collision formulas do not change. It follows that
\[
\sup_{\|a\|=1}\mathbb E_U d_{\rm TV}
(p_{\mathcal D(aa^*)},q_{r-1})=o(1).                      \tag{6}
\]
The supremum is outside the expectation.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.3.\enspace The residual for a pure missing label}{III.3. The residual for a pure missing label}}\label{b25}

We show for every unit \(a\in\mathcal K\) that \(p_{aa^*}/q\) under \(q\) tends to a mean-one exponential in probability over \(U\).

If \(M/n\to\infty\), apply the fresh-row argument of \S5 of \hyperref[partI]{Part I} at total count \(r\). The only input-law estimate in (12) there is the comparison after one deletion, exactly (6) here. The elementary linearity in a fresh output row holds for every input of fixed degree since that output contains a singleton. The posterior estimate (13) there still applies to \(r-1=n-2\) samples in dimension \(n\), since the upper factor is now \((1+t)^{n-2}\) against density \((n-1)(1-t)^{n-2}\). Thus the same integration gives the annealed exponential law.

If \(M/n\to c<\infty\), draw \(x\) uniformly on counts at size \(r\) and use scaled probabilities \(X=D_{M,r}p_{aa^*}(x)\), \(Q=D_{M,r}q(x)\). By (4), the second moment of \(X\) at every fixed \(x\) equals that of a fixed singleton input of size \(r\), by Schur orthogonality. Averaging gives \(\mathbb E X^2\to c+1\) by (11) of \hyperref[partII]{Part II}. The active twirl of the pure state is the same maximally mixed comparison, so \(\mathbb E XQ=\mathbb E Q^2\to(c+1)/2\). The fresh-singleton choice and \(Q\)-gradient estimate of \S6 there apply without change, since \(Q\) uses the original active dimension and \(r/n\to1\). The conditional mean \(Y\) of \(X\) off the unrevealed row obeys \(\mathbb E Y^2\le(c+1)/2+o(1)\) on the good set, by the spherical second moment \(2d/(d+1)\). Thus \(Y-Q\to0\) in mean square there by the cross term. The bad set has negligible mass by the second moments. The conditional beta law tends to the exponential. This proves the same annealed assertion in the linear regime.

For concentration of empirical tests at a single circuit, the derivative bound of Part I holds with an absolute constant on the whole one-hole space. In detail, for a Hermitian mode generator \(J\), subtract \(\operatorname{Tr}(I_{[n]}J)\) from its second quantization. Within the one-hole subspace the matrix has diagonal \(-J_{ii}\) and off-diagonal entries from hopping a particle into the hole, with Hilbert--Schmidt norm at most \(\|J\|_{HS}\). Outside the space each transfer leaves two active holes and produces either a double occupancy or a particle outside the active space. At most two source holes can produce any such output. The squared coefficients therefore sum to at most \(4\sum_i |a_i|^2\sum_{k,l}|J_{kl}|^2\), using the squared occupation factor at most two and the two-term Cauchy--Schwarz inequality. The variance is bounded by \(5\|J\|_{HS}^2\). As in the proof of (15) there, the empirical ratio test is Lipschitz and concentrates. This finishes the one-vector claim along every sequence of mode counts.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.4.\enspace Joint Gaussian measurements and arbitrary spectra}{III.4. Joint Gaussian measurements and arbitrary spectra}}\label{b26}\label{How-much69}

Apply the one-vector conclusion to each fixed unit linear combination of \(a_1,\ldots,a_k\). The independent common phase makes each complex scalar projection rotationally invariant, so its limiting law is standard proper complex Gaussian. For the conditional laws, first take a countable dense family of projections and an almost surely converging further subsequence of their characteristic functions from any subsequence. The conditional second moments of all coordinates are exactly one by normalization. This gives tightness and equicontinuity, hence the Cramér--Wold theorem gives (3) in probability. The intensity coordinates are uniformly integrable along such subsequences because they are nonnegative, converge in law and have mean one both before and after passage to the limit.

For a positive operator \(A\) on the hole space, write \(p_A\) for the linear extension of the measurement. With \(a=\operatorname{Tr}A\), (5) gives
\[
\tfrac12\mathbb E_U\|p_A-aq\|_1
\le C\big(\sqrt{\operatorname{Tr}A^2}+a n^{-1/6}(\log n)^{2/3}\big).
\tag{7}
\]
It applies to the positive and negative tails separately for a signed operator. Truncate either \(\rho\) or \(\rho-\tau\) to the \(k\) eigenvalues largest in absolute value. Since the trace norm is at most two, the remaining squared sum is at most \(4/(k+1)\). Equation (7) allows replacement of that entire tail by its trace times \(q\) at cost \(O(k^{-1/2})+o(1)\) in expected variation. The corresponding centered exponential tail has mean absolute value at most \(2/\sqrt{k+1}\) by independence. For fixed \(k\) use (3) and uniform integrability for the retained sum. The eigenvalues may vary with \(n\), by compactness and subsequences. Let \(k\to\infty\). This proves both formulas (1), including for differences of noncommuting states.

For \(Y=\sum\alpha_i(E_i-1)\), \(\mathbb E Y^2=\sum\alpha_i^2\) and \(\mathbb E Y^4=3(\sum\alpha_i^2)^2+6\sum\alpha_i^4\le9(\sum\alpha_i^2)^2\). Interpolation gives
\[
\tfrac16\sqrt{\operatorname{Tr}\rho^2}
\le\tfrac12\mathbb E|Y|
\le\tfrac12\sqrt{\operatorname{Tr}\rho^2}.
\]
This proves (2). The same bounds with \(\|\rho-\tau\|_{HS}\) hold for the second expression in (1). Uniformity means that a violating deterministic sequence would contradict the argument by subsequences.

\smallheading{Partial disclosure of the loss label.}
If a classical signal is generated independently of the interferometer and gives posterior probabilities \(p_i(s)\) for the missing label, the joint distance of signal and output from the experiment with the same signal and comparison counts is the average of the first expression in (1) at \(\alpha_i=p_i(s)\), up to \(o(1)\) in mean over circuits. This follows by conditioning, uniformity and the triangle inequality. In particular the criterion becomes \(\mathbb E_s\sum_i p_i(s)^2\to0\). It is a criterion for this explicit simulation under the joint law. It makes no assertion about an exceptional selected transcript with vanishing probability, a circuit-dependent choice of the input, or a lower bound on other classical methods.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{III.5.\enspace What can still be learned from many runs?}{III.5. What can still be learned from many runs?}}\label{b27}

Uniform deletion can make two experiments close while leaving the input identifiable from the law. For every positive number of survivors, the normalized one-particle density \(K\) on the active input space still determines the entire matrix \(\rho\), even when (2) holds. In the convention \(K_{ij}=\operatorname{Tr}(\rho a_j^\dagger a_i)/(n-1)\),
\[
(n-1)K_{ii}=1-\rho_{ii},\qquad
(n-1)K_{ij}=\rho_{ji}\quad (i\ne j).
\]
The off-diagonal operator moves a particle into the hole at \(j\) and leaves a hole at \(i\), with coefficient one. Each further uniform deletion leaves the normalized one-particle density unchanged by transitivity of partial trace. Thus the inverse on differences has Hilbert--Schmidt norm exactly \(n-1\). In the coherent case the off-diagonal information is essential.

If the experiment permits changing the mode basis between independent runs, a polynomial number of samples suffices for tomography. Use the coordinate basis and, for each pair \(i,j\), the two bases containing the sum and difference vectors and their imaginary analogues. From each count choose a uniformly random surviving particle. This is a one-particle measurement of \(K\). By the bounded-variable concentration inequality and a union bound, \(O(n^4\epsilon^{-2}\log(n/\delta))\) draws per basis suffice for entry errors \(O(\epsilon/n^2)\) in \(K\) with probability \(1-\delta\). Choosing the absolute constant appropriately gives Hilbert--Schmidt error at most \(\epsilon\) in \(\rho\) by the displayed inverse. This is a many-run experiment with selectable bases. The single-circuit, one-draw distances in (1) concern a different statistic.

\Needspace{10\baselineskip}\section*{Part IV. Separation from uniform counts}\label{partIV}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{IV.1.\enspace The limit for all mode and loss ratios}{IV.1. The limit for all mode and loss ratios}}\label{b29}

Use \(n\) singly occupied inputs, \(M\ge n\) modes, Haar \(U\), and \(k\) survivors after a uniform unobserved deletion, as in the \hyperref[partI]{argument in Part I}. Write \(p_k\) for the true count law, \(q_k\) for the common-direction comparison and \(u_k\) for the uniform law on all \(D_{M,k}\) weak compositions. These are all laws for a specified interferometer. Write \(\Phi\) for the standard normal cumulative distribution function.

\par\Needspace{6\baselineskip}\place{When-B9}
\par\Needspace{5\baselineskip}\startresult{Theorem}
Suppose \(n/M\to p\in[0,1]\) and \(k/n\to t\in[0,1]\). Put
\[
b=\frac{t(1-p)}{1+tp},\qquad w=-\log(1-b),
\qquad L_w=\exp(\sqrt w Z-w/2)
\]
for a standard normal \(Z\), with \(w=+\infty\) if \(b=1\). Then, in probability over the circuit and in mean,
\[
d_{\rm TV}(q_k,u_k)\longrightarrow 2\Phi(\sqrt w/2)-1 .
\]
The same limit holds for \(p_k\) whenever at least one photon is unobserved. When \(k=n\), the limit for \(p_n\) is \(\tfrac12\mathbb E|L_w E-1|\) for finite \(w\), with independent mean-one exponential \(E\), and is one for infinite \(w\). In particular
\[
\mathord{\quad M/n\to\infty,\quad k/n\to1
\quad\Longrightarrow\quad d_{\rm TV}(p_k,u_k)\to1.\quad} \tag{1}
\]
This includes \emph{every} sublinear number of lost photons, even alternating between zero and positive losses. With one loss the very same distribution is asymptotically perfectly distinguishable from uniform counts and within vanishing total variation of an explicit efficient sampler. The two comparisons ask different questions.
\end{statement}

For finite \(w\), the empirical distribution under \(u_k\) of \(D_{M,k}q_k(x)\) tends to \(L_w\) in probability over the circuit. The corresponding statement holds for \(p_k\) after at least one loss. For an ideal sample it is \(L_w E\). For infinite \(w\), the scaled probabilities tend to zero under uniform counts, in probability, despite having mean one. The question of distance from uniform has a history in Aaronson and Arkhipov, \emph{BosonSampling Is Far From Uniform}~\cite{ref9}. Here the reference includes all repeated-mode outcomes.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{IV.2.\enspace Reduction to the dilute, positive loss fraction case}{IV.2. Reduction to the dilute, positive loss fraction case}}\label{b30}\label{When-B27}

For \(p>0,\ t>0\) the law for \(Q=D_{M,k}q_k(x)\) follows from \S\S4--6 of \hyperref[partII]{Part II}, including \(p=1\). The ideal law there supplies the assertion at zero loss. For \(t=0\), use the harmonic weights of that proof. For \(j>0\) one has
\[
W_j(\sigma_k)\le\binom kj/D_{n,j}\le(k/n)^j ,
\]
so \(Q\to1\) in mean square. The \hyperref[partI]{argument in Part I} gives the physical law whenever at least one is lost.

For \(p=0,\ 0<t<1\), we prove the lognormal law below. To see immediately why this implies the critical case (1), fix \(0<s<1\) and delete uniformly down to \(\lfloor sn\rfloor\) particles. Uniform compositions go to uniform compositions, since the incoming weight from \(y+e_i\) is proportional to \(y_i+1\), whose sum is constant. Both \(p\) and \(q\) families are consistent under the same deletion. By contraction the limiting lower bound on either distance is
\(2\Phi(\sqrt{-\log(1-s)}/2)-1\). Let \(s\uparrow1\). Finally \(1-d_{\rm TV}(p_k,u_k)=\mathbb E_{u_k}\min(1,D_{M,k}p_k(x))\), which gives the asserted collapse under uniform sampling.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{IV.3.\enspace Second moment and paired traces as \(n/M\to0\)}{IV.3. Second moment and paired traces as n/M tends to zero}}\label{b31}

In the rest of the proof let \(p_n=n/M\to0,\ t_n=k/n\to t\in(0,1)\) and \(\lambda=k/M\). Keep all powers of \(p_n\) in the estimates. From the purity identity (10) of Part II, multiplied at fixed \(h\) by \(p_n^h\), the left side tends to one. The terms \(j<h\) vanish since their coefficients are \(O_h(p_n^{h-j})\) and their weights are bounded. The coefficient at \(j=h\) tends to \(t^{-h}\). Thus \(W_h(\sigma_k)\to t^h\). The geometric bound in \S2 gives
\[
\mathbb E Q^2\to(1-t)^{-1}.              \tag{2}
\]
Let \(x\) be independent uniform counts, \(A=\operatorname{diag}(x)-\lambda I\), \(P=U I_{[n]}U^*\), \(B=P-p_n I\), and
\[
S_j=p_n^{-j}\operatorname{Tr}((AB)^j).
\]
For any fixed finite set of positive indices,
\[
S_j\Longrightarrow
\begin{cases}
Z_j&\text{under the original measure},\\
Z_j+t^j&\text{under density }Q,
\end{cases}
\qquad Z_j\ \text{independent }N(0,jt^j).                \tag{3}
\]

Here are details on the uniformity in \(M\) of this step. The marginal of \(x\) is the same in both measures. For every fixed positive integer \(l\), \(\sum_i x_i^l/n\to t\) in probability. Indeed the degree-one contribution is \(k\) and the expected sum of each higher falling factorial of order \(d\) is \(M d!(k)_{\downarrow d}/(M)^{\overline d}=O_d(n p_n^{d-1})\). Also \(\max_i x_i=O(\log n)\) with high probability by the union bound \(M(k/(k+M-1))^h\) at height \(h\), using \(M(k/(k+M-1))=O(n)\). We work conditionally on sequences satisfying these moment limits and maximum bounds. All fixed positive power traces of \(A\) and \(B\) are \(O(n)\), and \(n^{-1}\operatorname{Tr} A^2\to t,\ n^{-1}\operatorname{Tr}B^2\to1\).

In the centered permutation calculation of \S5.1 of Part II, for total degree \(d\) in \(B\), every nonvanishing term after rescaling is bounded by \(C_d n^{u+v-d}\), where \(u,v\le d/2\) are the numbers of cycles of the two trace permutations. This is because \(M^{-d}p_n^{-d}=n^{-d}\). The off-diagonal terms of the inverse Gram matrix have an extra \(O_d(M^{-1})\). Only paired cycles survive, giving the first line of (3).

For later use the same calculation bounds the unnormalized trace of a cyclically alternating word of \(j\) centered factors from each algebra by \(O_{\mathbb P}(p_n^j)\), by its second moment. The factors may be centered polynomials of fixed degree with bounded coefficients. For a reduced alternating word with \(j\) factors in one algebra and \(j-1\) in the other, the bound is \(O_{\mathbb P}(p_n^{j-1})\). Indeed combine the two end factors cyclically. Their centered product gives the previous bound, while the scalar part is \(O(p_n)\) times the shorter odd word. The initial centered single trace is zero.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{IV.4.\enspace Tilting the plane and retaining the scale}{IV.4. Tilting the plane and retaining the scale}}\label{b32}

As in Part II, under density \(Q\) draw \(\phi\) with independent phases and squared coordinates Dirichlet with parameters \(1+x_i\). Independently draw a uniform projection \(P_0\) of rank \(n-1\). Set \(C=I-P_0,\ v=C\phi/\|C\phi\|\). Then \(P=P_0+vv^*\) has the desired law. Let \(B_0=P_0-(n-1)I/M\). The centered trace estimates of \S3 hold with this \(B_0\).

For \(K_j=A(B_0 A)^{j-1}\) we claim
\[
\frac{v^*K_jv}{p_n^j}\ \longrightarrow\
\begin{cases}t&j=1,\\0&j\ge2\end{cases}          \tag{4}
\]
in probability. Let \(R\) project onto the support of \(x\), of rank at most \(n\). Then \(\|RP_0\|=O_{\mathbb P}(\sqrt{p_n})\). One proof is to form \(P_0\) from \(M\)-by-\((n-1)\) independent complex Gaussians. The restricted block has norm \(O_{\mathbb P}(\sqrt n)\), and the full matrix has least singular value at least \(\sqrt M/2\) with high probability. For completeness, on a fixed unit vector the squared norm of the full Gaussian image is a sum of \(M\) mean-one exponentials, with tails \(\exp(-cM)\) for a fixed fractional deviation by the exponential moment. Use a fixed \(1/16\)-net of size at most \(33^{2n}\), first bounding the operator norm by the net maximum divided by \(1-1/16\), then extending the lower bound. The upper bound for the restricted block follows by the same net and the upper tail at a sufficiently large constant times \(n\).

Expanding \(K_j\) using \(\operatorname{diag}(x),P_0\) and scalar pieces gives
\[
\|K_j\|=O_{\mathbb P}(p_n^{j-1}\log^j n),\qquad
\|K_j\|_{HS}=O_{\mathbb P}(\sqrt n\,p_n^{j-1}\log^j n).
\]
In the original alternating string of length \(2j-1\), each junction between the two supports gives a factor \(O_{\mathbb P}(\sqrt{p_n})\) by inserting the support projections. Replacing a letter by its scalar part costs \(O(p_n)\) and removes at most two junctions. Every term with a nonscalar letter has rank at most \(n\). The all-scalar term has Hilbert--Schmidt norm \(O(\sqrt M\, p_n^{2j-1})\), also within the bound.

Conditional on \(x,P_0\), the mean of \(\phi^* C K_j C\phi\) is
\[
M^{-1}\operatorname{Tr}\big[C(I+A/(1+\lambda))C K_j\big].
\]
The conditional variance is bounded by
\((1+\max_i x_i)^2\|K_j\|_{HS}^2/(M+k)^2\) by the Dirichlet and phase second moments. Its square root is \(O_{\mathbb P}(p_n^j\log^{j+1} n/\sqrt n)=o_{\mathbb P}(p_n^j)\). Also \(\|C\phi\|^2\to1\) by independence and \(p_n\to0\). In the mean, replacing each \(C\) by \(I\) costs \(o_{\mathbb P}(p_n^j)\). To see this, any term with a \(P_0\) adjacent to an endpoint of \(K_j\) gains an extra junction or an endpoint scalar at that \(A\), hence a factor \(O_{\mathbb P}(\sqrt{p_n})\) in the operator bound above. Such terms have rank at most \(n\) and the remaining weight has norm \(O(\log n)\). Taking normalized trace gives the claim.

Now \(\operatorname{Tr} K_j=O_{\mathbb P}(p_n^{j-1})\). For \(j\ge2\), \(\operatorname{Tr}(A K_j)\) has the same bound by combining the end powers into \(A^3\), taking the centered part and the \(O(p_n)\) scalar part, and applying \S3. Division by \(M\) makes both errors \(o_{\mathbb P}(p_n^j)\). For \(j=1\), the main term is \(\operatorname{Tr}(A^2)/(M(1+\lambda))\sim t p_n\). This proves (4).

To expand \(B\), write \(\widetilde B_0=B_0-I/M\), so \(B=\widetilde B_0+vv^*\). In the trace without a rank-one factor, the linear correction from \(B_0\) to \(\widetilde B_0\) is \(-j\operatorname{Tr}K_j/M=o_{\mathbb P}(p_n^j)\). For \(l\ge2\) replaced factors, use the cyclic junction bound with \(2j\) original junctions. Each replacement costs \(1/M=p_n/n\) and removes at most two junctions. For a term containing a nonscalar letter the absolute trace is \(O_{\mathbb P}(n^{1-l}p_n^j\log^j n)\) by rank at most \(n\). The all-scalar trace is \(O(Mp_n^{2j}/n^l)\), also negligible. In (4) the same change of centering has no effect. A term with \(l\ge1\) replacements acquires \(n^{-l}\) in the bounds for the norm and Hilbert--Schmidt norm. Its normalized weighted trace is \(O_{\mathbb P}(p_n^j n^{-l}\log^{j+1}n)\) by the rank bound, with the all-scalar term bounded by \(O(p_n^{2j-1}/n^l)\). The preceding variance estimate still applies.

Each nonempty selection of rank-one factors now cuts the trace into products of the quadratic forms (4), with segment lengths summing to \(j\). Only the term choosing every position contributes in the limit. Its normalized contribution is \(t^j\). This proves the second line of (3).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{IV.5.\enspace Identifying the entire likelihood}{IV.5. Identifying the entire likelihood}}\label{b33}

The squared Gaussian mean shifts divided by their respective variances sum to \(\sum_{j\ge1}t^j/j=-\log(1-t)\). By (3), in any joint subsequential limit the conditional expectation of the scaled probability given the first \(J\) traces is
\[
\exp\left(\sum_{j=1}^J Z_j/j-\tfrac12\sum_{j=1}^J t^j/j\right).
\]
The second moment of the infinite conditional mean is \(1/(1-t)\), exhausting (2). Thus the scaled probability equals that lognormal limit. Empirical bounded Lipschitz tests concentrate by the derivative bound and Haar Poincaré argument of \S6 of Part II. Finally \(d_{\rm TV}(q_k,u_k)=\mathbb E_{u_k}(1-Q)_+\) is itself such a test. The integral of the lognormal below one gives the stated \(2\Phi(\sqrt w/2)-1\). This finishes the theorem.

For any fixed target error at the critical endpoint, the proof also gives a test based on a finite set of traces after deleting down to a fixed fraction of the original particles. Take \(s\) sufficiently close to one that \(-\log(1-s)\) is large. For the retained counts, threshold \(\sum_{j\le J}S_j/j\) halfway between its two limiting means \(0\) and \(\sum_{j\le J}s^j/j\). Both Gaussian variances equal the latter sum by (3). A sufficiently large fixed \(J\) gives the requested limiting error averaged over circuits. The physical retained law differs from the comparison by \(o(1)\). This tests uniformity and does not test a quantum device against the efficient common-direction sampler.

\Needspace{10\baselineskip}\section*{Part V. Symmetric powers and the two-copy weights}\label{partV}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{V.1.\enspace The two symmetric powers}{V.1. The two symmetric powers}}\label{b35}

Write \(D_{m,d}=\binom{m+d-1}d\), \(n=r+1\), and use a nonnegative spectrum \(\lambda\) of length \(r\). Write \(h_d\) for the complete homogeneous symmetric polynomial at this spectrum. In \(\operatorname{Sym}^r\mathbb C^r\) let \(v\) be the unit vector with singleton occupations. In \(\operatorname{Sym}^r\mathbb C^n\) let \(u_i\) have a hole at \(i\) and set \(\rho=n^{-1}\sum_i u_i u_i^*\). For a rectangular map \(H\) with squared singular values \(n\lambda_i\), set \(T=\operatorname{Sym}^r H\), \(Y=\operatorname{Tr}(\rho T vv^* T^*)/r!\). Let \(S\) denote the average over independent singular bases. Irreducibility gives \(S=n^r h_r/(r!D_{n,r}D_{r,r})\).
Here and below use \(r\ge2\). In two copies, the Pieri decomposition of \((\operatorname{Sym}^r\mathbb C^m)^{\otimes2}\) has one summand for each diagram \(\tau_j=(r+j,r-j)\), \(0\le j\le r\). Its dimension by the two-row Jacobi--Trudi formula is
\[
d_{m,j}=D_{m,r+j}D_{m,r-j}
\frac{(2j+1)(m-1)}{(r+j+1)(m+r-j-1)}.               \tag{5}
\]
The rectangular map \(T^{\otimes2}\) intertwines the corresponding summands by functoriality, as one can also see by factoring the rectangular diagonal map through a coordinate inclusion. Its squared Hilbert--Schmidt norm there is \(n^{2r}s_{\tau_j}(\lambda)\).

For the weights, use the bidegree \((r,r)\) part of
\(\operatorname{Sym}^{2r}(\mathbb C^m\otimes\mathbb C^2)\), identifying the copies with two colours. The Cauchy decomposition pairs the summand for \(\tau_j\) with the weight-zero line for spin \(j\) on the two colours. The matrix element of a real colour rotation through \(\theta/2\) on that line is \(P_j(x)\), for \(x=\cos\theta\) and the Legendre polynomial normalized at 1. Indeed on the central monomial of \(\operatorname{Sym}^{2j}\) the coefficient is
\(\sum_{a=0}^j\binom ja^2((x-1)/2)^a((x+1)/2)^{j-a}\), and the determinant factor of the representation is one. Thus the coefficients of the Legendre expansion of a colour overlap are the traces of the input density on the summands.

A doubly occupied mode with one particle of each colour contributes \(x\). The overlap for \(v^{\otimes2}\) is \(x^r\). Rodrigues' formula followed by \(j\) integrations by parts gives the weights
\[
w_j=\frac{2j+1}{2}\int_{-1}^1 x^rP_j(x)\,dx
=\begin{cases}
\dfrac{(2j+1)r!}{(r-j)!!(r+j+1)!!},&r-j\ \mathrm{even},\\
0,&r-j\ \mathrm{odd}.
\end{cases}                                                     \tag{6}
\]
In \(\rho^{\otimes2}\) the holes agree with probability \(1/n\). When they differ, \(r-1\) common modes and two singles give \(x^{r-1}(1+x)/2\). On the parity in (6) the left weights are consequently \((1+1/n)w_j/2\). The other parity has zero right weight.

Averaging both sides of the two-copy map, with (5) and (6), now gives exactly
\[
R:=\frac{\mathbb E[Y^2\mid\lambda]}{S^2}
=\sum_{j\equiv r\ (2)} b_j\pi_j,\qquad
b_j=\frac{1+1/n}{2}\frac{w_j^2D_{n,r}^2D_{r,r}^2}{d_{n,j}d_{r,j}},
\qquad \pi_j=\frac{s_{\tau_j}(\lambda)}{h_r(\lambda)^2}.         \tag{7}
\]
The \(\pi_j\) are nonnegative, with
\[
H_j=\frac{h_{r+j}h_{r-j}}{h_r^2},\qquad
\pi_j=H_j-H_{j+1},\qquad H_0=1,\quad H_{r+1}=0.                 \tag{8}
\]
The flip of the copies has trace \(h_r(\lambda_1^2,\ldots,\lambda_r^2)\) on the weighted tensor square and sign \((-1)^{r-j}\) on the \(j\)-summand. Equivalently, multiply \(\sum h_k z^k\) by \(\sum h_k(-z)^k\) and use (8). Hence
\[
0\le \sum_j(-1)^{r-j}\pi_j
=\frac{h_r(\lambda_1^2,\ldots,\lambda_r^2)}{h_r(\lambda)^2}
\le\frac{\lambda_1^r}{h_r(\lambda)}.                         \tag{9}
\]
The last inequality bounds one copy of each monomial by its maximum. No independence among the cofactors is assumed.
\Needspace{6\baselineskip}
\section*{\texorpdfstring{V.2.\enspace Uniform estimates for the weights}{V.2. Uniform estimates for the weights}}\label{b36}
Set
\[
f(u)=2(1+u)\log(1+u)-u\log u-u,\quad
A(x)=(1+x)\log(1+x)+(1-x)\log(1-x)
\]
Take \(0\log0=0\) and \(J_0=\lceil r^{17/24}\rceil\).
For the parity in (7), uniformly for \(0\le j\le r\), \(x=j/r\), Stirling gives
\[
\begin{aligned}
\log w_j&=-rA(x)/2+O(\log r),\\
\log(d_{m,j}/D_{m,r}^2)&=r[2A(x/2)-A(x)]+O(\log r)
\qquad(m=r,r+1),\\
\log b_j&=r[A(x)-4A(x/2)]+O(\log r).
\end{aligned}                                                       \tag{11}
\]
For \(j\le J_0\) we have the sharper estimates
\[
w_j=(1+o(1))\frac{2j+1}{r}e^{-j^2/(2r)},\quad
d_{m,j}/D_{m,r}^2=(1+o(1))\frac{2j+1}{2r}e^{-j^2/(2r)}.          \tag{12}
\]
For detail, divide \(w_j\) by \(2j+1\) and use
\[
\frac{\sqrt\pi\,\Gamma(r+1)}
{2^{r+1}\Gamma(1+(r-j)/2)\Gamma(3/2+(r+j)/2)}.
\]
At zero this expression is \(1/(r+1)\) by duplication, using the gamma interpolation even when \(r\) is odd. For \(D_{m,r+j}D_{m,r-j}/D_{m,r}^2\) the numerator gamma arguments shift by \(\pm j\) from \(m+r\) and the denominator ones from \(r+1\). Expanding the log gamma terms in opposite pairs leaves \(-j^2/(2r)\) in each logarithm, up to \(O((1+j)/r+j^2/r^2+j^4/r^3)\) including the elementary factors in (5). This tends to zero uniformly since \(17/24<3/4\). Thus \(b_j=2+o(1)\) there.
For the tail estimate define
\[
I(x)= f(1)-f(1-x)-x\log4-A(x)+4A(x/2).                 \tag{13}
\]
The strict inequality which makes the argument work is
\[
I(0)=0,\qquad I'(x)=\log\frac{(1+x/2)^2}{1+x}\ge c x^2
\quad(0\le x\le1).
\]
Finally, for \(0\le d\le 2r\), the factorial formula for \(D_{m,d}\) and Stirling's estimate give
\[
\log g_d^0=rf(d/r)+O(\log r),\qquad
g_d^0=d!D_{n,d}D_{r,d}/n^d .                            \tag{20}
\]
The errors are uniform, including at zero, by using \(\log k!=k\log k-k+O(\log(2+k))\) for each factorial.

\Needspace{11\baselineskip}
\section*{Part VI. Lossless sampling with unobserved internal states}\label{partVI}

\section*{VI.1.\enspace One distinguishable photon}\label{tagA}
Let \(U\) be Haar on \(U(M)\). At each input in a fixed set \(I\) of size \(n\le M\) there is one photon. The same spatial unitary acts on every internal state. The detector reports the total count in each spatial mode, without resolving the internal states. We keep every photon and every repeated count. Use total variation with the factor \(1/2\), and write \(*\) for addition of independent count vectors conditional on \(U\).

For \(A\subseteq I\), let \(p_A\) denote the count law of identical photons from \(A\), one in each input. Define \(q_A\) by drawing a uniform complex unit vector on the input span of \(A\), applying \(U\) and sampling \(|A|\) times from the squared coordinates of the resulting vector. Both laws put unit mass at zero for the empty set. Put \(w_i(e_j)=|U_{ji}|^2\). Thus \(p_{\{i\}}=q_{\{i\}}=w_i\).

Give photon \(i\) an internal state orthogonal to that of the other photons. Conditional on \(U\), the spatial record of the other photons is independent of its exit position. The alternatives for the tagged output are mutually orthogonal. The observed law is therefore
\[
        T_i=p_{I\setminus\{i\}}*w_i,\qquad
        T_i(x)=\sum_{j:x_j>0}|U_{ji}|^2p_{I\setminus\{i\}}(x-e_j).
                                                        \tag{21}
\]
There is no factor \(x_j\) in this formula. The input of the tagged photon can be known.

\par\Needspace{8\baselineskip}\place{tagone}
\startresult{Theorem A}
As \(n\to\infty\), uniformly in \(M\ge n\),
\[
 \mathbb E_U\max_{i\in I}d_{\rm TV}(T_i,q_I)\longrightarrow0,
 \qquad
 \max_{i\in I}\left|d_{\rm TV}(T_i,p_I)-1/e\right|
                                     \longrightarrow0            \tag{22}
\]
where the second limit holds in probability and in mean. The sampler in the first assertion has no input specifying which photon was tagged.
\end{statement}

There are three different records here. If the detector also reports the tagged output, one can subtract it, leaving an ideal \((n-1)\)-photon experiment. The distance from the comparison that retains the tagged output and uses \(q_{I\setminus\{i\}}\) for the rest tends to \(1/e\) by Part I. Erasing this one label gives (22). Erasing every internal distinction at the source gives \(p_I\), again at distance \(1/e+o_{\mathbb P}(1)\) from \(q_I\). For \(M=n\), \(q_I\) is exactly uniform on the weak compositions of \(n\).

More generally, if the exceptional photon has squared overlap \(a\) with the common internal state, decompose it into parallel and orthogonal components. Different numbers of orthogonal excitations cannot interfere in the record. The output law is \(a p_I+(1-a)T_i\). Consequently the distances to \(q_I\) and \(p_I\) are respectively \(a/e+o_{\mathbb P}(1)\) and \((1-a)/e+o_{\mathbb P}(1)\), simultaneously in \(i\) and \(0\le a\le1\).

\Needspace{10\baselineskip}
\section*{VI.2.\enspace Groups of identical photons and private labels}\label{tagB}

Suppose the internal states are constant on the blocks of a partition \(\mathcal P\) of \(I\), and orthogonal between blocks. Conditional on \(U\), each block has its own bosonic output. Their sum has law \(P_{\mathcal P}=\mathop{*}_{A\in\mathcal P}p_A\). This follows either by factorizing the Fock space over orthogonal internal modes or by summing the probabilities of the mutually orthogonal refinements of a spatial record.

Use the following classical rule. Let \(b_n=\lceil\log_2(n+1)\rceil\). Simulate blocks of size at most \(b_n\) exactly. For each larger block use \(q_A\), independently between blocks. Add the records. Denote the result by \(Q_{\mathcal P}\). In particular the single-block rule for large \(n\) gives \(q_I\).

\par\Needspace{8\baselineskip}\place{tagmany}
\startresult{Theorem B}
For every fixed positive integer \(L\), over partitions with at least two blocks, at most \(L\) nonsingleton blocks and arbitrarily many singletons,
\[
 \sup_{M\ge n}\ \sup_{\mathcal P}
        \mathbb E_U d_{\rm TV}(P_{\mathcal P},Q_{\mathcal P})
                                      \longrightarrow0.           \tag{23}
\]
The rule has polynomial cost. The two blocks in a two-block experiment can have any positive sizes. For a prescribed collection of \(\exp(o(M))\) such partitions the maximum distance tends to zero in probability and in mean.
\end{statement}

A product input for which the partition is random occurs naturally. Fix orthonormal internal vectors \(\xi_0,\ldots,\xi_n\). Let the state of photon \(i\) be
\[
         \sqrt{a_i}\,\xi_0+e^{\,{\rm i}\theta_i}\sqrt{1-a_i}\,\xi_i,
               \qquad 0\le a_i\le1 .
\]
In the expansion indexed by private labels, distinct sets have different total internal occupations, preserved by the interferometer and by the spatial count projectors. Thus the law \(P_a\) is the mixture formed by including each photon in the common block independently with probability \(a_i\) and making all the others singletons. Let \(Q_a\) use this same random partition and the classical rule. Write \(\pi=\prod_i a_i\).

\par\Needspace{8\baselineskip}\place{tagprivate}
\startresult{Theorem C}
Uniformly in deterministic parameter choices and \(M\ge n\),
\[
 \mathbb E_U\big\|P_a-Q_a-\pi(p_I-q_I)\big\|_1=o(1),
 \qquad d_{\rm TV}(P_a,Q_a)=\pi/e+o_{\mathbb P}(1).              \tag{24}
\]
If \(\sum_i(1-a_i)=O(1)\), \(Q_a\) may be replaced by \(q_I\) in both conclusions. In particular for a common pairwise amplitude overlap \(a_i=1-\gamma/n\), with \(\gamma\ge0\) fixed, the distance to \(q_I\) tends to \(e^{-1-\gamma}\). For equal \(a_i\) with \(n(1-a_i)\to\infty\), the classical rule has vanishing error.
\end{statement}

The parameter in the common-overlap example is the inner product of two different internal vectors, whose squared modulus is the visibility in the corresponding two-photon test. General Gram matrices need not have this private-label representation. Work on simulating partial distinguishability includes the interference expansions in \cite{tagref1,tagref2}. Our conclusions concern the size-dependent error of a particular sampler and retain all spatial collisions. They do not establish hardness for other samplers at any choice of the parameters.

The proof of (23) rests on one estimate. For two disjoint nonempty blocks \(A,B\) of sizes \(r,s\) with \(r\ge s\) and \(M\ge r+s\), we will show
\[
 \lim_{r\to\infty}\ \sup_{1\le s\le r,\ M\ge r+s}
          \mathbb E_U\|(p_A-q_A)*p_B\|_1=0.                      \tag{25}
\]
The case \(s=1\) estimates a signed measure after adding an independent photon. Deletion is a different operation and does not give this estimate by data processing. For \(M/r\to\infty\) the relation between the two operations will follow from a reversal identity. For bounded \(M/r\), a dimension estimate after conditioning on the second block takes its place.

\Needspace{9\baselineskip}
\section*{VI.3.\enspace Reversing one deletion}\label{tagrev}

Let \(u_k\) be uniform on the \(D_{M,k}\) count vectors with sum \(k\). Write \(D_k\) for deletion of one uniformly random particle and \(A_k\) for its upward reverse, which adds label \(j\) to \(y\) with probability \((y_j+1)/(M+k)\). Probability measures act on kernels from the left. Indeed \(u_k(y)A_k(y,x)=u_{k+1}(x)D_{k+1}(x,y)\) by the binomial coefficients. Comparing the off-diagonal entries and then using the row sums gives
\[
 A_rD_{r+1}=\alpha I+(1-\alpha)D_r A_{r-1},\qquad
             \alpha=\frac{M+2r}{(r+1)(M+r)}.                    \tag{26}
\]
For example, the two probabilities of replacing a label \(i\) by a different label \(j\) have numerator \(y_i(y_j+1)\) and denominators \((r+1)(M+r)\) and \(r(M+r-1)\).

Write \(\Delta=p_A-q_A\) in this section. Part I implies
\(\mathbb E\|\Delta D_r\|_1=o(1)\). Since \(\alpha\le 2/(r+1)\), (26) gives \(\mathbb E\|\Delta A_rD_{r+1}\|_1=o(1)\). To remove the last deletion we need two facts about the scale of the record.

For the \(r\)-dimensional input span write \(q_k^{[r]}\) for its random-direction law with \(k\) draws, even when \(k>r\). Write \(Q_k^{[r]}=q_k^{[r]}/u_k\). In the rest of this section \(M/r\to\infty\). Under the edge law \(y\sim u_r,\ x\sim A_r(y,\cdot)\), independently of \(U\), we have
\[
             \mathbb E\big|Q_r^{[r]}(y)-Q_{r+1}^{[r]}(x)\big|=o(1).
                                                                  \tag{27}
\]
Here and in edge integrals the expectation includes the circuit. To see (27), use the posterior in Part I.5 with input dimension \(r\) and \(r\) observations. Its mean purity under the comparison tends to zero. Indeed the proof of (13)--(14) there uses \(r-o(r)\) singletons and a two-direction bound \(\exp(o(r))(1+t)^r\). The overlap density is now \((r-1)(1-t)^{r-2}\), so the product on \(t\ge\eta>0\) still decays exponentially. The additional power of the overlap factor costs at most a factor two. A fresh row has conditional variance for \(Q_{r+1}^{[r]}\) bounded by
\[
       \frac{(M+r)^2}{d(d+1)}Q_r^{[r]}(y)^2
                            \operatorname{Tr}(A_y^2),
       \qquad d=M-|\operatorname{supp}y|,
\]
where \(A_y\) here is the posterior matrix of Part I.5. Its conditional mean differs from \(Q_r^{[r]}(y)\) by \(o(1)\) in mean absolute value, since deletion is consistent and the nonfresh part has expected mass \(O(r/M)\) for each of the two laws. Cauchy--Schwarz gives (27).

The second fact is uniform integrability of \(p_A/q_A\) under the joint law of the circuit and \(y\sim q_A\). Part I, Theorem 2 gives convergence in law to a mean-one exponential, and every first moment is one. In particular, for \(f=p_A/q_A-1\) and its truncation \(f_T\) to \([-T,T]\),
\[
 \lim_{T\to\infty}\limsup_{r\to\infty}
              \mathbb E_U\sum_y q_A(y)|f(y)-f_T(y)|=0.           \tag{28}
\]

Let \(g_T(x)=\sum_y D_{r+1}(x,y)f_T(y)\). By reversal, (27) and (28),
\[
 \mathbb E_U\|\Delta A_r-q_{r+1}^{[r]}g_T\|_1
             \le \epsilon_r(T)+T o(1),
 \qquad
 \epsilon_r(T)=\mathbb E_U\sum_y q_A(y)|f(y)-f_T(y)|.
\]
Testing this comparison against \(g_T\) gives
\[
 \mathbb E_U\sum_x q_{r+1}^{[r]}(x)g_T(x)^2
 \le T\mathbb E_U\|\Delta A_rD_{r+1}\|_1
                        +T\epsilon_r(T)+T^2 o(1).              \tag{29}
\]
Indeed \(\sum_x(\Delta A_r)(x)g_T(x)=\sum_y(\Delta A_rD_{r+1})(y)f_T(y)\).
For fixed \(T>1\) the limit of \(\epsilon_r(T)\) is
\(\mathbb E(E-1-T)_+=e^{-1-T}\) for a mean-one exponential \(E\), by the same convergence and uniform integrability. Thus \(T\epsilon_r(T)\) tends to zero in the iterated limit. Cauchy--Schwarz in (29) gives
\[
                       \mathbb E_U\|\Delta A_r\|_1=o(1).
\]
Replacing \(A_r\) by the addition of one uniform label costs at most \(2r/(M+r)\) in the \(\ell^1\) norm of each transition row. This proves the assertion for one uniform added label.

\Needspace{9\baselineskip}
\section*{VI.4.\enspace A fresh direction from a second group}\label{tagdilute}
\place{tagfresh}

We first allow the extra label to have probabilities \(|v_j|^2\), where conditionally on the columns in \(A\) and any further information, \(v\) is uniform on a subspace with projection \(P\) of rank \(d\ge M-2r\). The further information may select \(P\). In this argument \(\Delta\) must be determined by the information being conditioned on, and the marginal law of the columns in \(A\) remains Haar after averaging. The mean label law \(P_{jj}/d\) differs from uniform by at most \(2(M-d)/M\) in \(\ell^1\). For any real coefficients \(b_j\), the complex sphere second moment gives
\[
 \mathbb E_v\left|\sum_j b_j(|v_j|^2-P_{jj}/d)\right|^2
       \le \frac{\|P\operatorname{diag}(b)P\|_{\rm HS}^2}{d(d+1)}
       \le \frac{\sum_j b_j^2}{d(d+1)}.                         \tag{30}
\]
For output \(x\), use \(b_j=\Delta(x-e_j)\) when \(x_j>0\) and zero otherwise. In the sum of mean absolute errors one may replace these coefficients on the occupied positions by
\[
                D_{M,r}^{-1} Q_{r+1}^{[r]}(x) f_T(x-e_j).
\]
The cost is \(o(1)\) in the iterated limit. For detail, bound the expected absolute centered weight by \(2/d\). The resulting sum with factor \(1/M\) is the integral over \(y\sim u_r\) and an independent uniform label \(j\). This edge law is bounded by \((M+r)/M\) times the edge law in (27). Use (27)--(28) and \(M/d\to1\). With the new coefficients, (30) bounds the sum of the expected absolute deviations by
\[
       \frac{T\sqrt{r+1}}d\,\frac{D_{M,r+1}}{D_{M,r}}
                     =\frac{T(M+r)}{d\sqrt{r+1}} .
\]
It tends to zero for fixed \(T\). We have proved the required smoothing by a single such direction.

For a whole block \(B\), disintegrate its ordered sample into a uniformly retained count \(z\) of \(s-1\) particles and the last label. Let \(b\) be the unit all-singleton input on \(B\). Contract \(s-1\) factors of \(U^{\otimes s}b\) against an ordered list with count \(z\). The residual vector, after normalization, is the conditional spatial state of the last particle. Equivalently it is \(U_B h\) for a unit vector \(h\) determined by the rows in \(\operatorname{supp}z\) of the \(B\) columns. The probability of \(z\) depends only on those rows, since \(U_B\) is an isometry. Zero-probability records can be ignored.

Condition on \(U_A\), on \(z\), and on the revealed rows of \(U_B\). Let
\[
                 L=(\operatorname{ran} U_A+
                   \operatorname{span}\{e_j:z_j>0\})^\perp .
\]
The component of \(U_B h\) on \(L\), normalized, is uniform there by the remaining unitary symmetry. Its dimension is at least \(M-r-s+1\). To justify discarding the complementary component, set \(J=\operatorname{supp}z\), and let \(P_J\) denote coordinate projection. When
\(\|P_J U_A\|_{\rm op}^2\le1/2\), projection of any unit \(v\perp\operatorname{ran} U_A\) onto \(L^\perp\) has squared norm at most \(2\|P_Jv\|^2\). Indeed the columns \((I-U_AU_A^*)e_j\), \(j\in J\), have Gram matrix at least \(I/2\).

The norm condition holds with probability tending to one. Condition first on \(U_B,z\), which leaves \(U_A\) a uniform frame in its orthogonal complement. For each unit input vector, the squared norm of its image on \(J\) is dominated by the first \(|J|\) squared coordinates of a uniform vector in dimension \(M-s\), summed together. At any fixed positive threshold this probability is at most \(e^{-cM}\) for all large \(r\), by the exponential representation of the sphere since \(|J|\le r=o(M)\). A \(1/4\)-net of size at most \(9^{2r}\) suffices for the operator norm. Moreover
\[
       \mathbb E\|P_J U_B h\|^2\le 2(s-1)/(M+1).
\]
The left side is the probability that the last label repeats one of the preceding ones. Each pair coincides with probability \(2/(M+1)\) since the Haar-averaged two-particle law is uniform on compositions. The pure-state trace distance to the normalized projection is the norm of the discarded component. Its mean tends to zero, so the same holds for the label distance. If the projection is zero use an independent uniform direction on \(L\).

Apply (30) and the preceding smoothing argument, then add \(z\) and average. The distribution of \(z\) used on both sides is the same. This proves (25) whenever \(M/r\to\infty\).

\Needspace{9\baselineskip}
\section*{VI.5.\enspace Two groups with linearly many modes}\label{tagdense}
Suppose \(r+s\le M\le Cr\), \(1\le s\le r\). Put \(d=M-s\). Conditional on the \(B\) columns, the remaining columns are a uniform frame in a \(d\)-space. Identify that space with \(\mathbb C^d\) by an isometry \(V\) chosen from the conditioning data. On \(\operatorname{Sym}^r\mathbb C^d\) let \(X\) be the difference between the ideal input on the first \(r\) positions and the maximally mixed input on their symmetric power, with both densities embedded by zero. Its \(h\)-particle reductions \(X_h\) satisfy
\[
                  \|X_h\|_{\rm HS}^2=
                  \binom rh^{-1}-D_{r,h}^{-1}.                   \tag{31}
\]
The desired signed output is a measurement of the \(U(d)\)-rotate of \(X\) with effects
\[
 E_x=(\operatorname{Sym}^r V)^*
            \operatorname{diag}_{|y|=r}\big(p_B(x-y)\big)
                           (\operatorname{Sym}^r V),             \tag{32}
\]
where negative coordinates give zero. The effects are fixed under the remaining Haar integral. Compression of the square dominates the square of the compression. Summing in \(x\) therefore gives
\[
                   \sum_x\operatorname{Tr} E_x^2
                      \le D_{d,r}\sum_z p_B(z)^2.                \tag{33}
\]
This bound uses the full distribution of the other group, even if its size is comparable to \(r\).

We recall two consequences of the orthogonal splitting in Part II.2. In \(m\) modes the operator component of order \(j\) has dimension \(D_{m,j}^2-D_{m,j-1}^2\), with \(D_{m,-1}=0\). Its zero-weight space has dimension \(D_{m,j}-D_{m,j-1}\). Indeed the components through \(j\) have the representation of the operators on the degree \(j\) symmetric power, and the zero-weight operators there are exactly the diagonals. Schur averaging of the diagonal projection yields, with \(X^{(j)}\) denoting the component in the original degree \(r\),
\[
 W_j^{(m)}(X)=\frac{D_{m,r}}{D_{m,j}+D_{m,j-1}}
                         \|X^{(j)}\|_{\rm HS}^2.                \tag{34}
\]
Here \(W_j^{(m)}\) is the scaled mean squared diagonal of Part II.2. By that section and (31), \(W_j^{(d)}(X)\le1\). Hence for any integer \(L\ge1\), writing \(X_<\) for the sum over \(j<r-L\), we have for \(r\ge2\)
\[
 \|X_<\|_{\rm HS}^2\le 2\sum_{j<r-L}D_{d,j}/D_{d,r}
                       \le 6(2/3)^L,                            \tag{35}
\]
since \(D_{d,j-1}/D_{d,j}=j/(d+j-1)\le2/3\).

\smallheading{The orders near the top.}
For \(j\ge r-L\) and \(r\) sufficiently large depending on \(L\), the dimension in (34) is at least \(c_{C,L}D_{d,r}^2\). Schur orthogonality in (32) gives for \(X_\ge=X-X_<\)
\[
 \mathbb E_{U(d)}\sum_x|\operatorname{Tr}(E_x\,g X_\ge g^*)|^2
                 \le C_{C,L} D_{d,r}^{-1}\sum_z p_B(z)^2 ,
\]
where \(g\) denotes the action on the symmetric power. In fact each component contributes its squared norm times the squared norm of the corresponding component of \(E_x\), divided by the irreducible dimension. Use (33) and \(\|X\|_{\rm HS}\le1\). The ideal \(s\)-photon input has reduction purities \(1/\binom sh\). Applying the bound of Part II.2 at each order gives \(\mathbb E\sum_z p_B(z)^2\le(s+1)/D_{M,s}\). By Cauchy--Schwarz the square of the expected \(\ell^1\) contribution of the top orders is thus at most
\[
       C_{C,L}(s+1)\frac{D_{M,r+s}}{D_{M-s,r}D_{M,s}}=o(1).     \tag{36}
\]
For the last assertion the ratio is the product over \(0\le j<r\) of
\[
 \frac{1+2s/(M-s+j)}{1+s/(1+j)}
 \le 1-\frac{s(r-2-j)}{(r+j)(s+1+j)}.
\]
Only the final factor on the right exceeds one, and it is bounded by two. The first \(\lfloor r/2\rfloor\) factors have product bounded by
\(\exp[-c s\log(1+r/(3s))]\) for \(r\) large. This tends to zero for each bounded \(s\), and beats \(1/(s+1)\) whenever \(s\to\infty\), since \(s\le r\).

\smallheading{The remaining orders.}
Discard the convolution by \(p_B\) by \(\ell^1\) contraction. Before that convolution the unconditional orientation of the embedded \(X_<\) is given by a full Haar unitary on \(M\) modes. Indeed one first places the complementary frame, and then chooses a Haar basis of its complement. The cutoff in (35) was made in \(d\) modes. We now use a second cutoff in \(M\) modes.

Reduction commutes with isometric embedding, and maps different intrinsic orders to orthogonal components or zero by equivariance. Hence the squared norms of the reductions of \(X_<\) are bounded by (31). For a fixed integer \(J\ge1\), summing the full \(M\)-mode energies of orders \(h<r-J\) gives at most
\[
 \sum_{h<r-J} a_{M,r,h}
       \left(1-\frac{\binom rh}{D_{r,h}}\right)
             \le C_C/r+C_C e^{-c_C J}.                          \tag{37}
\]
For \(h\le r/2\) use \(h(h-1)/r\) for the parenthesis and geometric decay in \(h\) of the coefficient. For larger \(h\) it decays geometrically in \(r-h\), by Part II.3. At \(h\ge r-J\) the full \(M\)-mode prefactor in (34) is bounded by \(C_{C,J}\). Thus (35) bounds the sum over these orders by \(6 C_{C,J}(2/3)^L\). Scaled mean square bounds the squared mean \(\ell^1\) norm. Take \(J\) large first, then \(L\) large depending on \(J\), and finally \(r\) large. This proves (25) in the bounded-ratio case. Every sequence of ratios has a subsequence either bounded or tending to infinity, so the estimate is uniform.

\Needspace{9\baselineskip}
\section*{VI.6.\enspace The classical rule for several groups}\label{tagalgorithm}
\place{tagproofB}
If a block larger than \(b_n\) exists, start with a largest block \(A\) and any other block \(B\). Apply (25) and then convolve with the laws of all remaining blocks. This replaces the first block by \(q_A\) with \(o(1)\) expected error. To replace any further large block \(C\), condition on the shared direction used to produce \(q_A\). Its draws are independent given this direction. Reserve one, and convolve by the rest only after using it. The reserved draw has probabilities \(|(Uv)_j|^2\), where \(v\) is a unit vector in the span of \(A\), independent of \(U\). For each such \(v\), the columns belonging to \(C\) and \(Uv\) form a Haar frame. Apply (25) with \(s=1\), then average over \(v\). This argument estimates the change in the output law at each replacement. The same first block may be used in every estimate. At most \(L\) errors occur. If all blocks are small the rule is exact.

For completeness, a block of \(b\le b_n\) identical photons admits exact sampling in the arithmetic model by revealing an ordered list. Its reduced \(k\)-particle law is the uniform mixture over \(k\)-subsets of the occupied inputs. The probability of a particular ordered prefix \(i_1,\ldots,i_k\) is therefore
\[
   \frac{1}{k!\binom bk}
     \sum_{|S|=k}|\operatorname{per} U_{(i_1,\ldots,i_k),S}|^2 .
\]
The occupation factorials cancel when assigning a uniform order. For each possible next label evaluate these weights and normalize. A permanent on \(k\) rows is evaluated by accumulating partial products on column subsets in \(O(k2^k)\) operations. The total cost is polynomial since \(2^{b_n}\le2(n+1)\). For finite entries the prefix weights can be computed by rational arithmetic on a rounded frame orthonormalized by Gram--Schmidt. The unnormalized orthogonal columns are rational complex vectors, and their squared norm factors enter the squared permanents rationally. They are obtained by solving Gram systems of polynomial bit size. Operator norm perturbation \(\epsilon\) changes a \(b\)-fold tensor action by \(O(b\epsilon)\) on isometries, by telescoping. The small blocks can thus be sampled to any additional inverse-polynomial error in polynomial bit cost, as can the random-direction blocks by Part I.6.

To obtain simultaneity, the variation of an output law in a unit Hilbert--Schmidt infinitesimal direction is bounded in \(\ell^1\) by twice the standard deviation of the second-quantized generator. For a product of occupied blocks the variances add over internal states. In the occupied basis the bound is \(2\sum_{j\in I}\sum_i|H_{ij}|^2\le2\|H\|_{\rm HS}^2\) on their sum. Each comparison block is the average of its ideal block under input rotations within that block, by irreducibility. The same derivative bound thus holds after all replacements. The distances in (23) have a common Lipschitz bound for the geodesic metric and hence also for the chordal Hilbert--Schmidt metric by comparison of eigenangles. The unitary concentration inequality of Meckes and Meckes~\cite[Corollary 17]{ref1} gives tails \(2e^{-cM t^2}\) at distance \(t\) from the mean. A union bound proves Theorem B.

\Needspace{10\baselineskip}
\section*{VI.7.\enspace Why the sampler can ignore the tag}\label{tagignore}
\place{tagproofA}

Fix \(A=I\setminus\{i\}\), \(r=n-1\). By (25) it remains to prove
\[
                       \mathbb E_U\|q_A*w_i-q_I\|_1=o(1).        \tag{38}
\]
The change in dimension of the random direction matters here.

\smallheading{Dilute case.}
When \(M/r\to\infty\), (30) with the coefficients \(q_A(x-e_j)\), using \(f_T=1\) in the replacement step, permits replacing \(w_i\) by the uniform label. Indeed the extra column is uniform in the complement of \(U_A\). The uniform label may again be replaced by the transition \(A_r\), and (27) and reversal identify the result with \(q_{r+1}^{[r]}\) up to \(o(1)\) in expected \(\ell^1\).

Put \(m=r+1\). Conditional on the \(m\)-plane of \(I\), the \(r\)-plane of \(A\) is a uniform hyperplane. For a fixed output \(x\) of size \(m\) let \(L_x(v)\) be its multinomial likelihood divided by \(u_m(x)\), and \(\nu_x\) the posterior on directions in this \(m\)-plane, with density \(L_x/Q_m^{[m]}\) relative to uniform. The hyperplane average of the likelihood has conditional mean \(Q_m^{[m]}(x)\). Its conditional second moment divided by this mean squared is
\[
       \int\!\!\int\frac{m-2}{(m-1)(1-|\langle v,w\rangle|^2)}
                                 \,d\nu_x(v)d\nu_x(w).           \tag{39}
\]
Indeed two independent draws from one random hyperplane have a joint law invariant under simultaneous rotations and separate phases. Relative to two independent full-plane draws their density is the ratio of the two beta densities of \(t=|\langle v,w\rangle|^2\), which is the displayed factor.

On the good compositions of Part I.5 with \(m-o(m)\) singletons, the contribution from \(t>\eta\) to (39), averaged with weight \(Q_m^{[m]}\), is \(o(1)\) after restricting to \(Q_m^{[m]}\ge e^{-c_\eta m}\). Indeed (14) of that part now has \((1+t)^m\) and the extra denominator leaves a multiple of \(m(1-t)^{m-3}\). Their product on \(t>\eta\) is at most \(8m(1-\eta^2)^{m-3}\). Choose \(c_\eta\) below this exponential decay rate. The discarded records cost \(o(1)\) in expected \(\ell^1\) by the conditional first moment, since the bad compositions have vanishing uniform mass and the small likelihood region costs at most \(2e^{-c_\eta m}\). On \(t\le\eta\) the factor in (39) is at most \(1/(1-\eta)\). Subtract one to obtain the relative variance on the retained records, apply Cauchy--Schwarz with weight \(Q_m^{[m]}\), and send \(\eta\) to zero. This proves the rank change required in (38).

\smallheading{Bounded mode ratio.}
Pass to a subsequence \(M/r\to c<\infty\). Use the edge law of (27), with \(x=y+e_j\), and abbreviate \(Q=Q_{r+1}^{[r+1]}(x)\), \(Q'=Q_r^{[r]}(y)\). We have
\[
            \mathbb E|Q-Q'|^2=o(1),\qquad
            \mathbb E Q^2\longrightarrow(c+1)/2.                 \tag{40}
\]
In fact \(Q_r^{[r+1]}(y)\) is the conditional expectation of \(Q\) given \(U,y\) by the deletion identity. It is also the conditional mean of \(Q'\) given the full occupied plane and \(y\) by averaging over hyperplanes. All three second moments have the same limit by (9) in Part II.4. The two conditional variance identities and the triangle inequality prove (40).

To replace \(Q'\) by \(Q\) in the sum (21) for \(q_A*w_i\), the expected \(\ell^1\) cost is the edge integral of
\[
           \frac{(M+r)|U_{ji}|^2}{y_j+1}\, |Q'-Q|.
\]
The prefactor has bounded second moment by the sphere law, as the edge is independent of \(U\). Use (40). The resulting density relative to \(u_{r+1}\) is \(Q\) times
\[
          Z=\frac{M+r}{r+1}\sum_{j:x_j>0}|U_{ji}|^2 .
\]
Under the independent uniform record and Haar circuit, \(\mathbb E Z=1\) and \(\operatorname{Var}Z=O_C(1/r)\). Conditional on the support of \(x\), its unscaled column mass has the beta law with parameters the support size and its complement size, with the deterministic endpoint understood. The mean support size is \(M(r+1)/(M+r)\) and its variance is \(O(M)\) by counting the records with one and two prescribed coordinates positive. Now \(\mathbb E Q|Z-1|=o(1)\) by (40). This proves (38).

Combining (38) with (25) and the concentration argument of VI.6 proves the first part of (22), since there are only \(n\) choices. The second follows by the reverse triangle inequality and Part I, Theorem 2. The same concentration argument shows that the comparison with a separately reported tagged output holds simultaneously for all \(i\), by applying Part I to the remaining occupied inputs. This proves Theorem A.

\Needspace{8\baselineskip}
\section*{VI.8.\enspace The residual in the presence of private labels}\label{tagC}
\place{tagproofC}

For every nonempty set of private labels, Theorem B applies with at most one nonsingleton block. Its bound is uniform over the choices made before drawing the circuit. Thus averaging all those signed differences costs \(o(1)\) in expected \(\ell^1\). The empty set has probability \(\pi\), giving the signed estimate in (24). The distance assertion follows from Part I. For a fixed number of private labels, apply (38) successively, folding them into the common block one at a time. All intermediate occupied sets have size \(n-O(1)\), and convolution by the remaining labels is contractive. This gives \(o(1)\) expected distance between that branch of the classical rule and \(q_I\). When the expected number is bounded, truncate at any fixed number and then let that number tend to infinity, using Markov's inequality. This proves Theorem C.

In particular, with bounded expected number of private labels the entire law is within \(o(1)\) in mean total variation of
\[
                          \pi p_I+(1-\pi)q_I .
\]
This last mixture describes the residual even when the private labels have unequal probabilities. It is a statement about the law. The efficient sampler uses \(Q_a\) or, in this bounded-mean regime, \(q_I\). The approximation above does not require an algorithm for its ideal component.

\Needspace{11\baselineskip}
\section*{Part VII. A coherent superposition of tagged inputs}\label{partVII}
\section*{VII.1.\enspace The symmetric component}\label{super}

Allow the tag to be in superposition. Write \(|i\rangle\) for the input with the internal excitation in position \(i\) and the common orthogonal internal vector in the other \(n-1\) positions. Let \(\rho\) be any density on the span of these \(n\) orthogonal states. Put
\[
          e=n^{-1/2}(1,\ldots,1)^{\mathsf T},\qquad
          \theta=\langle e,\rho e\rangle .
\]
Write \(P_\rho\) for the law of the spatial counts with no internal resolution. Even the full diagonal of \(\rho\) does not determine the asymptotic distance from the classical law.

\par\Needspace{9\baselineskip}\place{tagcoherent}
\startresult{Theorem D}
For any sequence of density matrices specified independently of the circuit,
\[
 \sup_{M\ge n}\ \sup_{\rho}
 \mathbb E_U\left\|P_\rho-\theta p_I-(1-\theta)q_I\right\|_1
                          \longrightarrow0.                    \tag{41}
\]
Consequently the distance to \(q_I\) is \(\theta/e+o_{\mathbb P}(1)\), and the distance between \(P_\rho\) and \(P_\tau\) is
\(\left|\langle e,(\rho-\tau)e\rangle\right|/e+o_{\mathbb P}(1)\).
If \(M/n\to\infty\), the supremum over \(\rho\) in (41) may be taken \emph{inside} the expectation.
\end{statement}

For instance, compare \(e\) with
\(a_j=n^{-1/2}\exp(2\pi{\rm i} j/n)\), \(1\le j\le n\). Both give exactly the same label probabilities \(1/n\). The first gives the ideal law exactly. The second has vanishing distance from the classical law. Only the relative phases changed. This contrasts with the one-hole measurement of Part III, where both inputs are pure and the distance to the corresponding sampler tends to \(1/e\) for both.

There is an equivalent form without specifying a physical tag. For one particle per input, the internal state belongs to a tensor product with positions indexed by the inputs. Allow any density supported on the sum of the trivial and standard isotypic components for permutations of these positions, including arbitrary multiplicities and coherences. Then (41) holds with \(\theta\) equal to the total weight on the permutation-invariant subspace. We justify this assertion below.

\smallheading{An identity for each record.}
Let \(F_x\) be the normalized ideal bosonic amplitude for \(x\), and \(F_{-i}(y)\) the amplitude with input \(i\) omitted. Make the matrix
\[
        B_x(j,i)=U_{ji} F_{-i}(x-e_j),\qquad G_x=B_x^* B_x,
\]
with the usual zero convention. Thus \(P_\rho(x)=\operatorname{Tr}(\rho G_x)\) and \(G_x(i,i)=T_i(x)\). Expansion of the permanent in a designated copy of row \(j\), and then in column \(i\), gives
\[
        \sum_i B_x(j,i)=\sqrt{x_j} F_x,\qquad
        \sum_j\sqrt{x_j}\,B_x(j,i)= F_x .
\]
The square roots include the repeated-row factorials. Hence
\[
                      G_x e=p_I(x)e.                            \tag{42}
\]
There is exactly zero interference between the line \(\mathbb C e\) and its orthogonal complement in every individual count. The issue is the measurement on the complement.

For the isotypic formulation, order a list of output modes \(j_1,\ldots,j_n\) with counts \(x\). On internal tensors the amplitude operator is
\[
       \frac{1}{\sqrt{\prod_j x_j!}}
       \sum_{\pi\in S_n}\left(\prod_{\ell=1}^n U_{j_\ell,\pi(\ell)}\right)
                                       R_{\pi^{-1}},
                                                                  \tag{43}
\]
where \(R_{\pi^{-1}}\) sends the input at \(\pi(\ell)\) to position \(\ell\). To obtain (43) symmetrize the tensor of the distinct spatial inputs, project onto the specified ordered spatial list and multiply its squared norm by the number of distinct orderings of that list. Ordering the list differently changes the left side by a unitary on internal tensors. Its squared norm on a vector, or the corresponding quadratic form on a density, gives the spatial probability. On each copy of an irreducible permutation representation this group algebra element has the same matrix and acts trivially on the multiplicities. The one-tag space is the permutation representation, the direct sum of the constant line and the standard representation on \(e^\perp\). Thus partial trace on the multiplicities and removal of cross terms reduce the isotypic assertion to the one-tag assertion.

\Needspace{9\baselineskip}
\section*{VII.2.\enspace The estimate for two fixed inputs}\label{offdiag}
\place{tagproofD}

We shall prove, for \(a\ne b\), writing \(a,b\) here for input indices,
\[
                    \mathbb E_U\sum_x |G_x(a,b)|=o(1).          \tag{44}
\]
This does not follow by comparing the diagonal entries. There will also be a separate step for summing the off-diagonal entries in a delocalized state.

Write \(m=n-2\) and denote the two selected columns by \(u,v\). Let \(\psi\) be the normalized output vector from the other \(m\) inputs. For any spatial vector \(h\) write \(a^\dagger(h)\) for creation of one photon in \(h\), with adjoint \(a(h)\). Thus
\[
       (a^\dagger(h)\psi)(y)=\sum_\ell\sqrt{y_\ell}\,
                                         h_\ell\psi(y-e_\ell).
\]
For each \(x\), define \(T=T(x)\) by \((Th)_j=(a^\dagger(h)\psi)(x-e_j)\). The cross term in (44) is
\[
                \sum_j\bar u_j v_j\,\overline{(Tv)_j}(Tu)_j.   \tag{45}
\]
In this section \(T\) with no index denotes this linear map.

Suppose first that conditionally on \(\psi\) and a projection \(P\) of rank \(d\), the pair \(u,v\) is a uniform orthonormal pair in its range, with \(a(h)\psi=0\) there. We give an estimate when \(d\) is proportional to \(M\). The map
\[
             u\otimes v\ \longmapsto\
                      (u_j(a^\dagger(v)\psi)(y))_{j,y}
\]
is an isometry on this tensor product by the creation and annihilation relation. The partition \(x=y+e_j\) gives the cross term between the images of \(u\otimes v\) and \(v\otimes u\). We can replace the orthogonal pair by two independent uniform unit vectors in the same range at cost \(O(d^{-1/2})\) in the expected sum of absolute errors. Indeed project the second independent vector off the first and normalize. The expected change in vector norm is \(O(d^{-1/2})\), and Cauchy--Schwarz over the disjoint records bounds the sum by twice this change.

For a single such uniform \(h\), put \(Z_j=\bar h_j(Th)_j\), taking one \(x\) at a time. Let \(c_j=(TP)_{jj}\) and \(b_{x-e_j}=(TPT^*)_{jj}\), the latter depending only on the indicated record \(y=x-e_j\). The sphere fourth moment gives
\[
        \mathbb E ZZ^*=
         \frac{cc^*+\overline P\circ (TPT^*)}{d(d+1)},            \tag{46}
\]
where \(\circ\) is entrywise multiplication. The mean square of the inner product of two independent copies of \(Z\) is the squared Hilbert--Schmidt norm of this matrix. The second numerator has squared norm at most \(\sum_j b_{x-e_j}^2\), since
\(|(TPT^*)_{jk}|^2\le b_{x-e_j} b_{x-e_k}\) and \((|P_{jk}|^2)_{jk}\) has row and column sums at most one. Finally
\[
    \sum_{x,j}|c_j|^2=\sum_j\|a^\dagger(Pe_j)\psi\|^2=d,
      \qquad h_y^*:=b_y/d,\qquad \sum_y h_y^*=1.
\]
Here \(h^*\) is the law after adding an identical particle in a uniform direction of the empty subspace and averaging over that direction. For a nonnegative array \(f\) in one degree set
\[
       J(f)=\frac1M\sum_x\left(\sum_j f(x-e_j)^2\right)^{1/2}.
\]
This is bounded by \(\|f\|_1\), is convex and decreases under convolution with a probability by the triangle inequality and invariance under translations. Equations (45)--(46) bound the conditional expected sum in (44) by
\[
                  O(d^{-1/2})+\frac1{d+1}+\frac M{d+1}J(h^*).
                                                                  \tag{47}
\]

\smallheading{The dilute application.}
If \(M/n\to\infty\), condition on the other \(m\) columns, with \(P\) the complementary projection. Then \(d=M-m\) and \(h^*\) is an average of ideal \((m+1)\)-photon laws. By convexity it suffices to prove \(\mathbb E J(p_A)=o(1)\) for an ideal input of size \(r=m+1\). Use the same replacement as in VI.4 with \(f=p_A/q_A\), truncated at \(T_0\). The cost in the sum defining \(J\) is bounded by the \(\ell^1\) edge error there, tending to zero in the iterated limit by (27)--(28). The remaining sum is at most
\[
               \frac{T_0\sqrt{r+1}}M\frac{D_{M,r+1}}{D_{M,r}} .
\]
This proves (44) in the dilute case.

\Needspace{10\baselineskip}
\section*{VII.3.\enspace Removal of the two columns at bounded mode ratio}\label{offdense}

Suppose \(M/n\) is bounded. Condition now on \(u,v\) and use \(d=M-2\) for the dimension of their complement. First replace the other \(m\)-photon input by the maximally mixed density on the symmetric power of its active \(m\)-plane. We show that this changes the cross term by \(o(1)\) in expected \(\ell^1\). As in VI.5 let \(X\) be the difference on the \(d\) modes before the remaining Haar rotation, and split at \(m-L\).

For the top orders use the matrix of the functional (45) on background operators. Before compression to the \(d\) modes, it is the sum of the outer products of the vectors \(a(v)|x-e_j\rangle\) and \(a(u)|x-e_j\rangle\), with coefficients \(\bar u_j v_j\), up to taking an adjoint. For fixed \(x\) the vectors \(|x-e_j\rangle\) at occupied \(j\) are orthonormal. On their span the squared operator norm of \(a(u)\) is at most \(2\max_j x_j\). In fact the Gram matrix has diagonal \(\sum_\ell x_\ell |u_\ell|^2-|u_j|^2\) and its off-diagonal entries agree with a positive rank-one matrix with diagonal \(x_j |u_j|^2\). Hence the squared Hilbert--Schmidt norm of the compressed functional is at most
\[
            4M(\max_j x_j)^2 \|u\|_\infty^2\|v\|_\infty^2 .
\]
For uniform \(x\) its maximum has second moment \(O(\log^2 M)\) by the geometric tail from composition counts. For a Haar column the fourth moment of its maximum modulus is \(O(\log^2 M/M^2)\) by the sphere tail and a union bound. Schur orthogonality as in (36) and Cauchy--Schwarz therefore bound the squared mean \(\ell^1\) contribution by
\[
    C_{L,C}\left(\frac{D_{M,m+2}}{D_{M-2,m}}\right)^2
                                      \frac{\log^4 M}{M}=o(1).
\]
The dimension ratio is bounded for bounded \(M/n\).

For \(X_<\), use \(\sum_j|u_jv_j|\le1\) in (45). It suffices to bound the \(\ell^1\) norm of the diagonal of \(a^\dagger(u)X_<a(v)\) after the joint rotation, with all operators expressed in the same output basis. Before rotation these are two fixed empty modes and an operator on their complement. Its squared Hilbert--Schmidt norm remains \(\|X_<\|_{\rm HS}^2\). Its \(h\)-particle reduction for \(h\ge1\) is
\[
             \frac{h}{m+1}a^\dagger(u)(X_<)_{h-1}a(v).
\]
To see this, symmetrize the distinguished particle among the \(m+1\) positions on each side. Terms tracing out a distinguished position vanish by orthogonality, leaving the normalized insertion on the retained positions with factor \(h/(m+1)\). The scalar reduction is zero. By (31) and orthogonality of the retained orders, the squared reduction norm times \(\binom{m+1}h\) is bounded by \(h/(m+1)\). Apply Part II.2, valid also for general complex operators by the orthogonal splitting. Up to order \(h<m+1-J\) the sum of the energies is at most \(C_C/(m+1)+C_C e^{-c_C J}\), using the same geometric series as in (37). For the top \(J+1\) orders apply (34)--(35). The same successive choice of \(J,L\) as in VI.5 proves the claimed replacement.

\smallheading{The mixed background.}
Represent the replacement by a uniform direction \(z\) on the active \(m\)-plane and \(\psi=z^{\otimes m}\). For the expected absolute error use convexity to keep the individual directions. Unconditionally \(z,u,v\) form a Haar triple. Given \(z\), apply (47) with \(P=I-zz^*\) and rank \(M-1\). Write \(f_k\) for the multinomial law of \(k\) draws with probabilities \(w_j=|z_j|^2\). By dropping the projection in \(b_y\),
\[
      h_y^*\le\frac{\sum_j y_j f_m(y-e_j)}{M-1}
                =\frac{M+m}{M-1}(f_m A_m)(y).
\]
The last law adds a uniform label with probability \(M/(M+m)\) and otherwise duplicates a uniformly chosen one of the \(m\) draws. It is a mixture of convolutions of \(f_{m-1}\) with independent labels or with a doubled label. Hence it suffices to bound \(\mathbb E_z J(f_{m-1})\). For \(k=m-1\) use
\[
       J(f_k)=
       \mathbb E_{x\sim f_{k+1}}
          \left(\sum_j\left(\frac{x_j}{(k+1)Mw_j}\right)^2\right)^{1/2}.
\]
The expected contribution of \(Mw_j<\epsilon\) is at most \(\epsilon\) by the sum bound and the sphere marginal. The rest is at most
\((\mathbb E\sum_j x_j^2)^{1/2}/(\epsilon(k+1))=O(1/(\epsilon\sqrt m))\)
since averaging \(z\) makes \(x\) uniform on compositions. This proves (44) also in the bounded-ratio case.

\Needspace{10\baselineskip}
\section*{VII.4.\enspace From one pair to every fixed state}\label{offsum}

For a fixed unit vector \(a\perp e\), we may uniformly permute its coordinates while taking the expectation over \(U\), by invariance under input permutations. For any zero-diagonal matrix \(H\) and uniform permutation \(\pi\),
\[
        \mathbb E_\pi |a_\pi^* H a_\pi|^2
                       \le \frac{C}{n(n-1)}\sum_{i\ne j}|H_{ij}|^2 .
                                                                  \tag{48}
\]
To check this, group the expanded square by the equality patterns of the four indices, with the first two distinct and the last two distinct. For each pattern the sum of the corresponding products of two coordinates and two conjugates of \(a\) is bounded by an absolute constant. Remove distinctness restrictions by inclusion--exclusion. A singleton sum is zero, and every sum of products with multiplicity at least two has modulus at most one by \(\|a\|_2=1\). The uniform average of the absolute products of the two entries of \(H\) for that pattern is at most the average squared off-diagonal entry by Cauchy--Schwarz, since both ordered pairs are marginally uniform. There are a bounded number of patterns. This gives (48).

Apply (48) with \(H\) the off-diagonal part of \(G_x\). Write \(t_i=T_i(x)\), \(\bar t=n^{-1}\sum_i t_i\) and \(q=q_I(x)\). Positivity gives \(|H_{ij}|^2\le t_i t_j\) for \(i\ne j\). Put \(b=n^{-1}\sum_{i:t_i>2q}t_i\). In the average on the right of (48) the terms with either index exceptional contribute at most \(4b\bar t\). The rest contribute at most \(2q\) times the average of \(|H_{ij}|\). Now
\[
             \mathbb E_U\sum_x b
                 \le\frac2n\sum_i\mathbb E_U\|T_i-q_I\|_1=o(1)
\]
by Theorem A. Take square roots in (48), sum over \(x\) and average using Cauchy--Schwarz, \(\sum_x\bar t=\sum_x q=1\), and (44). The total expected absolute off-diagonal contribution tends to zero uniformly for fixed \(a\perp e\). The diagonal contribution differs from \(q_I\) by \(o(1)\) in mean \(\ell^1\) by Theorem A. Equation (42) and spectral decomposition give (41) for mixed states, and the two distance formulas follow by Part I.

Finally, for a single input with one photon at each specified position and any internal state, the variance bound of VI.6 continues to hold. Transfers with different ordered pairs land in orthogonal spatial occupation spaces. A transfer into an occupied mode has operator norm at most \(\sqrt2\) on the initial space, since joining two internal vectors is \(\sqrt2\) times the symmetric projection, and a transfer into an empty mode is isometric. Thus the same concentration estimate holds for each fixed vector in \(e^\perp\). A net of mesh \(\epsilon\) on its unit sphere has size at most \((1+2/\epsilon)^{2n}\). When \(M/n\to\infty\) a union bound works at every fixed \(\epsilon>0\). Measurement contracts trace distance, so passing from the net to all vectors costs at most \(2\epsilon\) in \(\ell^1\). Let \(\epsilon\downarrow0\) and use boundedness to conclude the stronger assertion of Theorem D.

\Needspace{10\baselineskip}
\section*{VII.5.\enspace An equivalent experiment on the positive line}\label{scalarlaw}

Observe the interferometer and one complete count vector. The unknown parameter is now the internal density of VII.1. Compare this experiment with one observation \(z>0\) of density
\[
                f_\theta(z)=(1-\theta+\theta z)e^{-z}.           \tag{49}
\]
This is a mixture of the rate-one exponential and the rate-one gamma law of shape two. The single variable carries all the asymptotically accessible information, in the following precise sense.

\par\Needspace{7\baselineskip}\place{tagscalar}
\startresult{Theorem E}
There are probability kernels in both directions between the spatial experiment and (49), independent of the unknown state, with total variation errors tending to zero uniformly over the family and \(M\ge n\). Here \(U\) is Haar and is part of the observation. For \(M/n\to\infty\) the same conclusion holds conditionally on a typical \(U\), with the worst error over states tending to zero in probability. The assertion concerns one observation.
\end{statement}

\par\Needspace{6\baselineskip}\place{tagproofE}
For each \(U\) sort the records by \(R_x=p_I(x)/q_I(x)\), using a fixed order to break ties. Ignore null records. Partition \((0,1)\) consecutively into intervals of lengths \(q_I(x)\) in this order. If \(t\) is uniform, let \(x(t)\) denote the corresponding record and \(z(t)=-\log(1-t)\). This coupling satisfies
\[
                 \delta_U=\int_0^1|R_{x(t)}-z(t)|\,dt
                                  \longrightarrow0
\]
in probability and in mean. Indeed Part I, Theorem 2 gives weak convergence of the conditional likelihood law in probability. Along any subsequence take a further subsequence with almost sure weak convergence. The quantiles then converge almost everywhere to the continuous strictly increasing exponential quantile. Both quantiles are nonnegative with integral one, so convergence holds in \(L^1\) by integrating the pointwise minimum. Finally \(0\le\delta_U\le2\).

Given \(U,x\), draw \(t\) uniformly on its interval and output \(z(t)\). Given \(z\), draw \(U\) from Haar, take \(t=1-e^{-z}\), and output \(U,x(t)\). For the conditional version use the given circuit in both directions. On the common uniform interval the model \((1-\theta)q_I+\theta p_I\) has density \(1-\theta+\theta R_{x(t)}\) after randomization, while (49) has density \(1-\theta+\theta z(t)\). Thus either kernel has error at most \(\theta\delta_U/2\) for the mixture model. Add the error in (41), using the appropriate order of expectation and supremum. This proves Theorem E.

For example, the largest total variation distance between two members of (49) is \(1/e\), attained at the endpoints. The best equal-prior success probability for distinguishing the two endpoint laws is \((1+1/e)/2\), achieved by thresholding at one. The same limiting optimum holds for the corresponding spatial experiment. The construction of the kernels sorts the full likelihood table. Its cost is unrestricted. The efficient sampler of Part VI uses no such table.

\Needspace{12\baselineskip}
\section*{Part VIII. Permutation symmetry and the spatial law}\label{partVIII}

\section*{VIII.1.\enspace Internal states of bounded mean defect}\label{many}

There is a version of (41) with no choice of a distinguished photon or even of a common internal vector. As in (43) take an internal density \(\rho\) on \(n\) tensor factors, indexed by the singly occupied inputs. The internal dimension is arbitrary and can depend on \(n\). Allow entanglement between all the factors. Write
\[
  \Pi=\frac1{n!}\sum_{\pi\in S_n} R_\pi,\qquad
  \theta=\operatorname{Tr}(\rho\Pi),\qquad
  D=\frac1n\sum_{i<j}\big(1-\operatorname{Tr}(\rho R_{(ij)})\big).
                                                               \tag{50}
\]
The defect \(D\) is half of \(n-1\) times the mean discrepancy of a swap from one. The use of the symmetric weight as a measure of indistinguishability is established in the literature, see e.g.\ Englbrecht et al.~\cite{symprojector}. Here the question is what remains visible in the entire output law at a known random circuit.

\par\Needspace{10\baselineskip}\place{manyfull}
\startresult{Theorem F}
For every finite \(C\),
\[
 \sup_{M\ge n}\ \sup_{\rho:\ D\le C}
      \mathbb E_U\|P_\rho-\theta p_I-(1-\theta)q_I\|_1
                                      \longrightarrow0.          \tag{51}
\]
The conclusion and the two kernels of Theorem E for a Haar circuit included in the observation hold more generally on any family for which \(n-\lambda_1\) is uniformly tight under the distribution of the permutation type \(\lambda\) of \(\rho\). The circuit is observed and drawn from Haar. The state is specified independently of it.
\end{statement}

In particular an internal state entirely orthogonal to symmetric tensors, of bounded \(D\), has an efficient sampler requiring no information about the state. With \(\theta\) general the distance to the same sampler is \(\theta/e+o_{\mathbb P}(1)\). For any two prescribed states in the family their spatial distance is the difference of their symmetric weights in absolute value divided by \(e\), up to \(o_{\mathbb P}(1)\). The assertions follow by the triangle inequality and Part I. Here and below the limiting statements on probabilities of errors are over the circuit.

\par\Needspace{6\baselineskip}\place{manyproof}
\smallheading{Reduction to ordered tuples.}
We use the branching and content rules for the symmetric groups \cite[Theorem 5.8]{branch}. The type \(\lambda\) has probability \(\operatorname{Tr}(\rho\Pi_\lambda)\), where \(\Pi_\lambda\) projects onto the corresponding isotypic subspace. The central operator \(\sum_{i<j}(I-R_{(ij)})\) acts on this type by
\[
      h_\lambda=\binom n2-\sum_{(i,j)\in\lambda}(j-i),
      \qquad \tfrac12 n r\le h_\lambda\le n r,\qquad
      r=n-\lambda_1.                                            \tag{52}
\]
Indeed the sum of the transpositions is the sum of the Young--Jucys--Murphy elements. The content sum is at most \(\sum_i\binom{\lambda_i}2\le n(\lambda_1-1)/2\). It is at least \(\binom{n-r}2-r(r+1)/2\), by placing the remaining boxes as low as possible. Thus \(\mathbb E r\le 2D\).

Fix \(k\ge1\). The permutation module on ordered injections \(S=(s_1,\ldots,s_k)\) into the \(n\) input positions is induced from the trivial representation of \(S_{n-k}\). By branching it contains precisely the types with \(r\le k\), since one can remove \(k\) boxes to reach a row exactly in this case. For \(r=k\), each sum over one free coordinate of a vector of that type is zero. In fact each summation intertwines with the module on \((k-1)\)-tuples, which omits the type. By (43) a single isometric copy of each type suffices for the measurement. We shall prove for every unit vector in this module having all those sums zero that its output is within \(o(1)\) of \(q_I\) in expected \(\ell^1\), uniformly for fixed \(k\).

\Needspace{8\baselineskip}
\section*{VIII.2.\enspace Retaining one mismatched coordinate}\label{multipair}

Realize the module by giving the photons at \(s_1,\ldots,s_k\) distinct orthogonal internal vectors, the rest having one common orthogonal vector. Use \(S\) also for the set of its entries in a set difference. Write \(F_{-S}\) for the amplitude of the identical background from \(I\setminus S\). The effect \(G_x\) in this module satisfies the exact convolution formula
\[
 G_x(S,T)=\left[(\overline{F_{-S}} F_{-T})*
          \eta_{s_1 t_1}*\cdots *\eta_{s_k t_k}\right](x),
 \qquad \eta_{ab}(e_j)=\overline{U_{ja}}U_{jb}.                   \tag{53}
\]
The product in parentheses is pointwise. Resolve all tagged outputs before summing their amplitude products. Each ordered list of their output labels occurs once, also when several coincide. This gives (53). In particular \(G_x\) is positive and \(\sum_xG_x=I\). By (25) and (38), the diagonals differ from \(q_I\) by \(o(1)\) in expected \(\ell^1\). Indeed first smooth the background by one tag, and then incorporate each of the fixed number of remaining tags by (38).

We claim
\[
     \max_{S\ne T}\ \mathbb E_U\sum_x |G_x(S,T)|=o(1),           \tag{54}
\]
uniformly in \(M\ge n\). Choose any mismatched coordinate, with \(a=s_i\ne t_i=b\), and retain only \(\eta_{ab}\). The other convolutions contract \(\ell^1\) by Cauchy--Schwarz, even when the corresponding columns occur elsewhere in (53). Put \(u=U_a,\ v=U_b\). The left background may contain \(v\) but never \(u\). The right may contain \(u\) but never \(v\). This leaves exactly four possibilities.

\smallheading{An estimate in an empty space.}
Suppose that conditional on the remaining data the two columns form a uniform orthonormal pair in an empty space of rank \(d\), with \(M/d\) bounded. Write \(L(v),R(u)\) for the two normalized background vectors, each either fixed or obtained by creation in the indicated direction on a fixed state annihilated by that space. The same emptiness is assumed for a fixed background. Replace the pair by independent unit vectors as in VII.2 at cost \(O(d^{-1/2})\). Indeed both maps \(u\otimes L(v)\) and \(v\otimes R(u)\) have norm one and change in norm by at most the change of the second direction with the first held fixed. Grouping coordinates into records contracts the resulting bound on the sum of absolute cross terms.

For one side \(H(w)\), define
\[
       Z_x(w)_j=\bar w_j H(w)(x-e_j),\qquad
       h(y)=\mathbb E_w |H(w)(y)|^2,\qquad
       K_x=\mathbb E_w Z_x(w)Z_x(w)^* .
\]
In the creation case (46)--(47) give
\[
                  \sum_x\|K_x\|_{\rm HS}\le d^{-1}+(M/d)J(h).
                                                                  \tag{55}
\]
In the fixed case the covariance is the entrywise product of \(\overline P/d\) with the outer product of the amplitude vector on the predecessors of \(x\). The same proof gives (55) without \(d^{-1}\). By independence the expected squared absolute cross term for a record is \(\operatorname{Tr}(K_x^L K_x^R)\). Cauchy--Schwarz first in Hilbert--Schmidt norm and then over records bounds the sum of mean absolute values by the geometric mean of the two bounds (55).

If \(M/n\to\infty\), condition on the occupied columns other than \(u,v\) and use their orthogonal complement. In either case \(h\) is an ideal law or an average of such laws of size \(n-k\), Haar after removing the conditioning. The estimate of \(J\) at the end of VII.2 and convexity apply to both. This proves (54) for these ratios.

\Needspace{8\baselineskip}
\section*{VIII.3.\enspace A common background and finitely many insertions}\label{multidense}

Suppose \(M/n\) is bounded. Put \(\ell=|S\setminus T|=|T\setminus S|\),
\(m=n-k-\ell\), \(d=M-k-\ell\). Condition at first on the \(k+\ell\) columns in \(S\cup T\). The other occupied columns carry \(m\) common photons. As in VII.3 replace this common density by the maximally mixed density on the symmetric power of its active plane. Here is the estimate for this replacement.

For the two disjoint sets of \(\ell\) columns in the symmetric difference write \(C_1,C_2\) for the products of their creation operators, in the order appropriate to the two backgrounds. These are isometries on the common background space. When \(\ell=0\) they are identities. With \(X\) the difference of the common densities before rotation, the expression to estimate is the diagonal after both insertions, convolved with \(\eta_{ab}\). As in (35), split the common operator at order \(m-L\) in \(d\) modes.

For the high orders the functional of the rotated operator at \(x\) is, up to adjoint and compression,
\[
         C_1^*\left(\sum_{j:x_j>0}\bar u_j v_j
                          |x-e_j\rangle\langle x-e_j|\right) C_2.
\]
For clarity, let \(E_b(x)\) be the span of all occupations obtained by deleting \(b\) particles from \(x\). For a unit vector \(w\) the map \(a(w):E_b(x)\to E_{b+1}(x)\) has squared norm at most \((b+1)\max_j x_j\). Each output coefficient is a sum over at most \(b+1\) predecessors, since the index belongs to the support of the deleted occupation. Apply Cauchy--Schwarz and sum the squares, using \(\sum_j |w_j|^2=1\) at each predecessor. Iteration from \(b=1\) bounds the squared Hilbert--Schmidt norm of the functional by
\[
         C_k(\max_j x_j)^{2\ell}
                       M\|u\|_\infty^2\|v\|_\infty^2 .
\]
Consequently the squared expected \(\ell^1\) contribution is at most
\[
        C_{k,L,C'}\left(\frac{D_{M,m+\ell+1}}{D_{d,m}}\right)^2
                              \frac{(1+\log M)^{2\ell+2}}M ,
               \qquad M\le C'n.                                \tag{56}
\]
This uses Schur averaging over the remaining \(d\) modes as in (36), followed by the same maximum bounds as in VII.3 with fixed moments. The dimension ratio is bounded, by the factorial formula with finitely many shifts and \(M\asymp m\).

For the lower orders drop the convolution. The inserted operator \(Y=C_2 X_< C_1^*\) before the full Haar rotation has the same Hilbert--Schmidt norm as \(X_<\). Its normalized reduction at \(h\) vanishes for \(h<\ell\) and otherwise equals
\[
    Y_h=\frac{\binom m{h-\ell}}{\binom{m+\ell}h}
                 C_2 (X_<)_{h-\ell} C_1^* .                     \tag{57}
\]
Indeed all inserted columns on each side must survive, since they are orthogonal to the opposite side. In the symmetric embedding their retained positions give precisely the probability of retaining \(\ell\) specified entries in a uniform \(h\)-subset. The operators on the right act in the reduced degrees. Formula (57) also covers \(\ell=0\). Thus by (31)
\[
 \binom{m+\ell}h\|Y_h\|_{\rm HS}^2
  \le \frac{\binom m{h-\ell}}{\binom{m+\ell}h}
      \left(1-\frac{\binom m{h-\ell}}{D_{m,h-\ell}}\right).
\]
The right side is at most one and at most \(h^2/m\). Use the coefficient \(a_{M,m+\ell,h}\) of II.2 for orders below \(m+\ell-J\) and (34)--(35) for the remaining orders. As in (37) the total scaled mean square is bounded by
\(C_{C',k}(m^{-1}+e^{-c_{C',k}J})+C_{C',k,J}(2/3)^L\).
Here averaging the conditional rotations and the selected columns together gives a full Haar rotation of this fixed inserted operator. Sending \(J,L,m\) successively large in that order proves the replacement.

\smallheading{After replacement.}
Keep the uniform direction \(z\) on the common plane before taking absolute values as an upper bound by convexity. Unconditionally this direction and the special columns are a Haar frame. Condition on \(z\) and all special columns other than \(u,v\). The available rank is \(M-O_k(1)\), so (55) applies. We need \(\mathbb E J(h)=o(1)\) for the occupation law of \(z^{\otimes m}\) after creation in a fixed number \(s\le k\) of further mutually orthogonal Haar directions perpendicular to \(z\). An average over one of the directions is allowed by convexity.

Write \(f_m\) for the multinomial law given \(z\), and \(g_s\) for the random law after these \(s\) creations. We claim that for every \(y\)
\[
    \left(\mathbb E[g_s(y)^2\mid z]\right)^{1/2}
          \le C_{k,C'} (f_m A_m\cdots A_{m+s-1})(y).             \tag{58}
\]
Indeed the amplitude is multilinear in the \(s\) columns. For a fixed coefficient tensor \(W\) its contraction has fourth moment at most
\(C_s M^{-2s}\|W\|_{\rm HS}^4\). Condition on all but the last column and apply the sphere fourth moment on the complement of the revealed frame. For the vector of remaining contractions use the triangle inequality in \(L^2\) for their squared moduli and proceed by induction on the slices of \(W\). This proves the bound also for the conditional Haar frame with \(z\) fixed.

The squared norm of the coefficient tensor of the amplitude at \(y\) is obtained by summing the squared coefficients over all ordered choices of the added labels. One creation sends a squared coefficient array \(f\) to \(\sum_j y_j f(y-e_j)\), which in degree \(b\) is \((M+b)(f A_b)(y)\). Thus the squared norm is the right-hand probability in (58) multiplied by \(\prod_{j=0}^{s-1}(M+m+j)\). This proves (58).

Take the mean of each Euclidean norm in \(J\) using (58). The chain of additions on the right can be generated by inserting a fresh uniform label or copying an earlier label chosen by index, as in VII.3. Condition on these choices of operations and indices, independently of the label values. At least \(m-s\) of the original draws are never copied. The resulting count has a convolution factor \(f_{m-s}\). Therefore
\[
             \mathbb E J(g_s)\le C_{k,C'}\mathbb E J(f_{m-s})
                              \longrightarrow0
\]
by the multinomial estimate of VII.3. This finishes (54).

\Needspace{9\baselineskip}
\section*{VIII.4.\enspace Summing the interference terms}\label{multisum}

Index the injection module by its \(N=n(n-1)\cdots(n-k+1)\) ordered tuples. Let \(c\) be a unit vector with zero sums in each free coordinate, extended by zero on repeated tuples, and let \(c_\pi\) be a uniform permutation of the input labels. We use two bounds. In the second, \(\mathcal O\) ranges over the orbits of pairs of distinct tuples under simultaneous permutation. Write \(\operatorname{av}_{\mathcal O}\) for the uniform average on an orbit. For every zero-diagonal matrix \(H\),
\[
 \begin{split}
       \mathbb E_\pi c_\pi c_\pi^* &\preceq (C_k/N)I,\\
       \mathbb E_\pi |c_\pi^* H c_\pi|^2
         &\le C_k\max_{\mathcal O}
                          \operatorname{av}_{\mathcal O}|H_{ST}|^2 .
 \end{split}                                                      \tag{59}
\]
To prove both bounds, fix the complete equality pattern of the indices in two or four tuples. The sum of products of the corresponding coefficients or their conjugates, with this exact pattern, has modulus \(O_k(1)\). Remove inequalities between distinct classes by inclusion--exclusion. A sum with a label occurring just once vanishes by the zero marginal. A repeated label within a tuple gives zero. In the remaining sums each free label occurs in at least two factors. Sum out one label at a time by bounding the sum of the product of the incident absolute values by the product of their Euclidean norms in that label. This is H\"older with exponent the number of incident factors, followed by monotonicity of counting norms. At the end each factor has contributed its full Euclidean norm one.

For the first bound, two tuples sharing \(j\) labels have a pattern with order \(n^{2k-j}\) realizations and at most \(O_k(n^{k-j})\) choices in each row. Thus the maximum absolute row sum is \(O_k(n^{-k})\). For the second, in the expansion of the square, average the matrix entries over the realizations of a four-tuple pattern. Each of the two pairs separately is uniform on its orbit. Cauchy--Schwarz bounds the absolute product average by the maximum in (59). Multiply by the bounded coefficient sum and add the finitely many patterns. This proves (59).

We may average over \(\pi\) by Haar invariance. For a record \(x\) write \(t_S=G_x(S,S)\), \(q=q_I(x)\) and let \(B_x\) project onto the coordinates with \(t_S>2q\). The first bound of (59) gives
\[
 \mathbb E_{U,\pi}\sum_x\|G_x^{1/2}B_x c_\pi\|^2
   \le \frac{2C_k}N\sum_S\mathbb E_U\|G_\cdot(S,S)-q_I\|_1=o(1).
\]
Because \(\sum_x G_x=I\), Cauchy--Schwarz shows that replacing \(c_\pi\) at each record by \((I-B_x)c_\pi\) changes the expected sum of absolute probability differences by \(o(1)\). The corresponding diagonal change is \(o(1)\) by the same estimate. For the off-diagonal part \(H\) of \((I-B_x)G_x(I-B_x)\), positivity gives \(|H_{ST}|^2\le 2q |G_x(S,T)|\). Use the second bound of (59), bound the maximum by the sum over the finitely many orbits, and sum the square roots over \(x\) by Cauchy--Schwarz with \(\sum_x q_I(x)=1\). Equation (54) makes the result \(o(1)\). The unclipped diagonal law converges to \(q_I\) by its individual diagonal estimates.

This proves (51) on every type with fixed \(r=k\ge1\). The trivial type gives \(p_I\) exactly. The group algebra in (43) separates types and acts identically on copies. Average over the type weights, first truncating at any fixed \(k\) and charging at most twice the omitted mass in \(\ell^1\). Tightness removes this cost. The proof of Theorem E now applies verbatim to the joint observation of \(U\) and the counts. This proves Theorem F.

\Needspace{11\baselineskip}
\section*{Part IX. The permanent from pairwise measurements}\label{partIX}

\section*{IX.1.\enspace A uniform additive estimate}\label{pairs}

Consider independent internal states, pure or mixed, with density matrices \(A_i\). Suppose we are given only the two-particle visibilities
\(v_{ij}=\operatorname{Tr}(A_i A_j)\) for \(i\ne j\). For pure inputs with unit vectors \(\psi_i\), these are the squared moduli of the off-diagonal entries of the Gram matrix \(G=(\langle\psi_i,\psi_j\rangle)\). They can miss phases in longer cycles. The following formula describes the precision with which they determine the symmetric weight, without any rank or closeness assumption. Set
\[
    D=\frac1n\sum_{i<j}(1-v_{ij}),\qquad
    b_i=\frac1n\sum_{j\ne i}(1-v_{ij})-\frac Dn,\qquad
    B=\prod_{i=1}^n(1-b_i).                                     \tag{60}
\]
Here \(0\le b_i\le1\) and \(\sum_i b_i=D\). For nonnegativity, take unit vectors \(x_i=A_i\oplus(1-\operatorname{Tr} A_i^2)^{1/2} e_i\) in the real Hilbert space of Hermitian matrices with the Hilbert--Schmidt inner product enlarged by \(n\) orthogonal directions. The squared distance formula gives \(b_i=\|x_i-\bar x\|^2/2\) with \(\bar x=n^{-1}\sum_i x_i\). The upper bound follows directly from (60).

\par\Needspace{9\baselineskip}\place{weightbound}
\startresult{Theorem G}
With an absolute constant \(C_0\), for every product density,
\[
              \left|\operatorname{Tr}\left(\Pi\bigotimes_i A_i\right)
                                - B\right|\le C_0/n .            \tag{61}
\]
In particular every positive semidefinite Hermitian \(n\times n\) matrix with diagonal one satisfies
\[
        \left|\frac{\operatorname{per}G}{n!}-B\right|\le C_0/n,
                     \qquad v_{ij}=|G_{ij}|^2 .                 \tag{62}
\]
No function of these pairwise data has worst case error \(o(1/n)\), even for pure inputs in dimension three.
\end{statement}

The expression in (60) uses \(O(n^2)\) arithmetic operations. The estimate is additive at the indicated normalization. In particular it gives no relative estimate for an exponentially small permanent at this scale. For pure states the symmetric weight is \(\operatorname{per}G/n!\) by expanding \(\Pi\), and every such \(G\) is a Gram matrix.

The distribution of the number of boxes below the first row is also accessible from the same data. Denote by \(R\) this random integer in the type measurement and by \({\rm Ber}(t)\) the Bernoulli law of mean \(t\).

\par\Needspace{10\baselineskip}\place{shape}
\startresult{Theorem H}
For every product density,
\[
 d_{\rm TV}\left(\mathcal L(R),\ \mathop{*}_{i=1}^n{\rm Ber}(b_i)\right)
                    \le \frac{64D^2+16D}{n}.                     \tag{63}
\]
For \(D=O(1)\), uniformly over the product densities with that bound and \(M\ge n\),
\[
       \mathbb E_U \|P_\rho-Bp_I-(1-B)q_I\|_1=o(1).
                                                                  \tag{64}
\]
If \(D\to\gamma<\infty\) and \(\max_i b_i\to0\), \(R\) converges in total variation to a Poisson variable of mean \(\gamma\), and the spatial distance to \(q_I\) tends in probability to \(e^{-1-\gamma}\).
\end{statement}

\Needspace{8\baselineskip}
\section*{IX.2.\enspace Coupling the first row to independent trials}\label{pairproof}
\place{shapeproof}

Let \(w\) be a unit eigenvector for the largest eigenvalue of \(A=\sum_i A_i\). Write
\[
  A=(n-\Delta)ww^*+T,\qquad Tw=0,\quad
  T\succeq0,\quad \operatorname{Tr}T=\Delta,\qquad
  d_i=1-\langle w,A_i w\rangle .
\]
Then \(\sum d_i=\Delta\). The swap sum and the Hilbert--Schmidt norm give
\[
 D=\frac{n^2-\operatorname{Tr} A^2-\sum_i(1-\operatorname{Tr} A_i^2)}{2n},
 \qquad 0\le\Delta-D\le\frac{\Delta^2+\Delta}{n},\qquad
 D\ge\left(\frac12-\frac1n\right)\Delta .                       \tag{65}
\]
Indeed \(\operatorname{Tr}T^2\le\Delta^2\), \(1-\operatorname{Tr} A_i^2\le2d_i\), and \(\operatorname{Tr} A^2\le n(n-\Delta)\). For later use, \(\Delta-D\ge0\) for any unit \(w\) if \(\Delta\) denotes its summed failures, since \(\Delta\) is then at least the minimum over \(w\).

Count the number \(K\) of tensor slots detected perpendicular to \(w\). Its law is the sum of independent Bernoulli trials of probabilities \(d_i\). The operator counting the failures commutes with all permutations, so \(K\) and \(R\) admit a joint measurement. In this coupling \(R\le K\) exactly. In the sector with \(K=j\), every tensor with a specified set of \(j\) failed positions is invariant under permutations of the other \(n-j\) positions. Its permutation orbit therefore contains only types with first row at least \(n-j\), by branching. These tensors span the sector. On the other hand (52) gives \(\mathbb E R\ge D\), whence
\[
        \Pr(K\ne R)\le \mathbb E(K-R)\le\Delta-D.                \tag{66}
\]
In particular \(0\le\theta-\prod_i(1-d_i)\le\Delta-D\), where \(\theta=\Pr(R=0)\). This coupling and this last bound hold for every choice of \(w\).

For the maximizing direction above, direct expansion of each row gives
\[
 b_i-d_i=\frac{(\Delta-D)-\Delta d_i-\operatorname{Tr}(A_iT)
                                  -(1-\operatorname{Tr} A_i^2)}n .
\]
Using \(\sum_i\operatorname{Tr}(A_iT)=\operatorname{Tr}T^2\) and retaining the cancellation in (65) gives
\[
            \sum_i|b_i-d_i|\le 3(\Delta-D),                     \tag{67}
\]
since the three subtracted terms have sum \(2n(\Delta-D)\). Couple the Bernoulli trials coordinatewise. Equations (66)--(67) give error at most \(4(\Delta-D)\).

For \(n\ge2\), use \(n\sum_i\operatorname{Tr} A_i^2\ge\operatorname{Tr} A^2\) in (65) to get \(D\ge (1-1/n)\Delta/2\ge\Delta/4\). This gives (63). For \(n=1\) both laws are concentrated at zero. Equation (64) follows from (51) and (63) at zero. When \(\max b_i\to0\) and \(D\to\gamma\), the characteristic function \(\prod_i(1+b_i(e^{{\rm i}t}-1))\) converges to that of the stated Poisson law, since \(\sum b_i^2=o(1)\). Fourier inversion gives convergence of every mass and hence convergence in total variation. Evaluating the probability at zero gives the spatial distance by (64) and Part I. This proves Theorem H.

\Needspace{9\baselineskip}
\section*{IX.3.\enspace The uniform estimate and its optimal order}\label{pairuniform}
\place{weightproof}

It remains to obtain (61) at unbounded \(D\). The need for uniformity is real, since the upper bound in (63) can then exceed one. Write \(a=\prod_i(1-d_i)\). Along the segment from \(d\) to \(b\), the sum of the coordinates is at least \(D\). Thus every partial derivative of the product of their complements has modulus at most \(e^{1-D}\). By (65)--(67),
\[
                |a-B|\le 3e^{1-D}(\Delta^2+\Delta)/n=O(1/n).
                                                                  \tag{68}
\]

For any group \(S\) of \(s\ge2\) factors, let \(D_S\) have the normalization \(1/s\) in (60), \(\theta_S\) denote its symmetric weight, \(\Delta_S=\sum_{i\in S}d_i\) for the original direction \(w\), and \(a_S=\prod_{i\in S}(1-d_i)\). Then
\[
       0\le\theta_S-a_S\le\Delta_S-D_S,\qquad
                         \theta_S\le e^{-D_S/2}.                \tag{69}
\]
The first estimate is (66). For the second choose a matching of disjoint pairs covering all but at most one vertex. A uniform such matching contains each pair with probability at least \(1/s\). Thus some matching has total discrepancy at least \(D_S\). A symmetric state passes every pair symmetry test in this matching. Their joint success probability for the product input is
\(\prod_{\{i,j\}}(1-(1-v_{ij})/2)\le e^{-D_S/2}\).

We prove \(\theta-a=O(1/n)\). For \(\Delta\le1000\) this follows from (65)--(66). For \(\Delta\ge n/1000\) it follows from (69) and \(D\ge\Delta/4\). In the remaining range split the indices uniformly into two sets \(S,T'\) of sizes differing by at most one. We may choose the split so that
\[
  \min(\Delta_S,\Delta_{T'})\ge\Delta/3,\qquad
  (\Delta_S-D_S)+(\Delta_{T'}-D_{T'})
                  \le 16(\Delta^2+\Delta)/n.                    \tag{70}
\]
In fact \(\Delta_S\) has mean \(s\Delta/n\) and variance at most \(\Delta\) by sampling without replacement, so a deviation above \(\Delta/8\) in modulus has probability at most \(64/\Delta\). Also \(\mathbb E D_S=(s-1)D/(n-1)\). The expectation of the second left side is \(\Delta-D+D/(n-1)\le 3(\Delta^2+\Delta)/n\), and Markov's inequality proves existence. The numerical cutoffs ensure both \(D_S,D_{T'}\ge\Delta/4\).

Full symmetry implies symmetry in each part. Independence of the parts and (69)--(70) now give
\[
  0\le\theta-a\le\theta_S\theta_{T'}-a_Sa_{T'}
        \le 16e^{-\Delta/8}(\Delta^2+\Delta)/n=O(1/n).
\]
Together with (68) this proves the upper bound.

\smallheading{The phase ambiguity.}
Take orthonormal \(w,u,v\) and \(n-2\) copies of \(w\). Add \((w+u)/\sqrt2\) and, respectively in two experiments,
\[
                 (w+v)/\sqrt2,\qquad
                 (w+\exp(2\pi{\rm i}/3)u)/\sqrt2 .
\]
Both have all the same pairwise squared overlaps. In particular the last two vectors have squared overlap \(1/4\) in either experiment. Project onto symmetric tensors separately with zero, one and two entries orthogonal to \(w\). In both cases the zero term has squared norm \(1/4\). For the one-entry part the summed perpendicular vector is \((u+v)/2\) or \((1+\exp(2\pi{\rm i}/3))u/2\), and its squared norm is divided by \(n\). For two entries the squared norm of the symmetrized perpendicular pair is divided by \(\binom n2\), with the common amplitude factor \(1/2\) before squaring. The respective weights are
\[
         \frac14+\frac1{2n}+\frac1{4n(n-1)},\qquad
         \frac14+\frac1{4n}+\frac1{2n(n-1)} .
\]
Their difference is \((n-2)/(4n(n-1))\). Every rule using only the visibilities incurs at least half this error on one of the two inputs. This proves Theorem G.

Thus a datum lost in pairwise measurements affects the normalized permanent at the first order allowed by (61). The conclusion concerns this scalar for independent inputs. Formula (64) identifies a regime where it also describes the limiting spatial experiment. For entangled inputs the swap expectations alone need not determine \(\theta\). For instance for \(n\ge4\) a state of type \((n-1,1)\) and a mixture of the trivial type with type \((n-2,2)\) of weight \(n/(2n-2)\) on the latter have identical individual swap expectations after permutation averaging, by (52). Their symmetric weights tend to zero and \(1/2\), respectively. Theorem F gives spatial distance tending to \(1/(2e)\).

\Needspace{12\baselineskip}
\section*{Part X. How many photons determine the interference?}\label{partX}
\section*{X.1.\enspace Agreement of all reduced density matrices}\label{threshold}

Knowing the entire internal state on every small set of photons is a much stronger observation than knowing every pairwise visibility. Even this information can miss the full limiting difference between the ideal law and the random-direction sampler.

Say that \(\rho\equiv_t\tau\) if their reduced density matrices coincide on every subset of at most \(t\) of the \(n\) input positions. Write \(\theta_\rho=\operatorname{Tr}(\Pi\rho)\). The states may be mixed. Let \(\omega_{n,t}\) be the supremum of \(|\theta_\rho-\theta_\tau|\) over such pairs, allowing arbitrary internal dimension. Use \(\omega^{(2)}_{n,t}\) when each photon carries only a qubit. The data in this definition are exact marginals.

\par\Needspace{12\baselineskip}\place{hiding}
\startresult{Theorem I}
For \(n\ge3\), \(2\le t\le n\) and \(d=\lfloor t/2\rfloor\), with \(T_d\) the Chebyshev polynomial of the first kind,
\[
  1-C_1t^2/n\ \le\ \omega^{(2)}_{n,t}
   \ \le\ \omega_{n,t}
   \ \le\ \frac{2}{1+T_d(n/(n-2))}                              \tag{71}
\]
for an absolute constant \(C_1\). The lower bound can be realized with both defects in (50) bounded by an absolute constant and one symmetric weight exactly zero.

In particular, for every \(t=o(\sqrt n)\) there are two internal qubit preparations with \(\rho\equiv_t\tau\) for which, uniformly in \(M\ge n\),
\[
 \mathbb E_U d_{\rm TV}(P_\rho,p_I)+
 \mathbb E_U d_{\rm TV}(P_\tau,q_I)=o(1),\qquad
 d_{\rm TV}(P_\rho,P_\tau)\ \longrightarrow\ 1/e                 \tag{72}
\]
where the last limit holds in probability and in mean. For \(t/\sqrt n\to\infty\) every such pair of bounded defect has vanishing expected spatial distance.
\end{statement}

Thus \(\sqrt n\) is the order of marginal size required for fixed sufficiently small uncertainty about the symmetric weight. For \(2\le t=o(\sqrt n)\) even the departure of the worst ambiguity from one has order \(t^2/n\), by \(T_d(\cosh u)=\cosh(du)\). In the square case one member of (72) gives asymptotically uniform weak compositions. In the other, the limiting distance from uniform is \(1/e\). For this pair every experiment restricted to any one set of at most \(t\) input photons has exactly the same law. This statement concerns the marginals of a preparation. Access to all the photons in one run is a different observation.

\par\Needspace{8\baselineskip}\place{minimax}
\startresult{Theorem J}
For qubits the exact worst ambiguity is
\[
 \omega^{(2)}_{n,t}
   =2\min_{\deg f\le\lfloor t/2\rfloor}
      \max_{0\le r\le\lfloor n/2\rfloor}
       \left|{\bf1}_{r=0}-f\big(r(n+1-r)\big)\right| .           \tag{73}
\]
The maximum is over integers. Extremizers may be taken to be mixtures of states made from singlet pairs and identical unpaired qubits by random permutations and a common random rotation.
\end{statement}

\Needspace{9\baselineskip}
\section*{X.2.\enspace A local polynomial and an exact moment problem}\label{localpoly}
\place{hidingproof}

Set \(H=\sum_{i<j}(I-R_{(ij)})\). Its zero space is the symmetric subspace. By (52) every other eigenvalue lies in \([n,n(n-1)]\). Indeed for the lower bound on a type with \(r\ge1\) the content of the lower rows sums to at most \(\binom r2-r\), so \(h_\lambda\ge r(n+1-r)\ge n\). The upper bound follows from the norm of each term. A power \(H^j\) is a sum of operators supported on at most \(2j\) positions. Thus \(\rho\equiv_t\tau\) implies equality of the expectations of all polynomials in \(H\) of degree at most \(d\).

Map \([n,n(n-1)]\) affinely onto \([1,-1]\) by \(x\mapsto u(x)\). Then \(u(0)=n/(n-2)\). The polynomial
\[
          f(x)=\frac{T_d(u(x))}{1+T_d(u(0))}
\]
satisfies \(\|\Pi-f(H)\|_{\rm op}\le 1/(1+T_d(u(0)))\), including on the zero space. Taking the two expectations proves the upper bound in (71).

\par\Needspace{7\baselineskip}\place{minimaxproof}
\smallheading{Realizing the moment problem.}
For qubits only diagrams of at most two rows occur. Indeed a diagram with three or more rows restricts by branching to include the alternating representation on three positions, absent since \(\bigwedge^3\mathbb C^2=0\). The eigenvalues of \(H\) are therefore
\[
                           h_r=r(n+1-r).
\]
For each \(0\le r\le n/2\) prepare \(r\) disjoint singlet pairs and \(n-2r\) copies of \(|0\rangle\). Average over all permutations and over a common Haar rotation in \(SU(2)\). Denote the resulting state by \(\sigma_r\). It is supported on the indicated eigenvalue. To check this, write \(J=\tfrac12\sum_i\boldsymbol{\sigma}_i\) for the total spin, with \(\boldsymbol{\sigma}_i\) the three Pauli matrices at position \(i\). The identity \(2R_{(ij)}=I+\boldsymbol{\sigma}_i\cdot\boldsymbol{\sigma}_j\) gives \(H=n(n+2)I/4-J^2\). The total spin of each singlet annihilates it and the identical remaining qubits are symmetric. Applying the same identity on those qubits gives \(J^2=(n-2r)(n-2r+2)/4\) there. The averaging commutes with \(H\).

Measure every qubit along the same axis. The total number \(Y\) of ones in \(\sigma_r\) is uniform on
\[
                              r,r+1,\ldots,n-r.                 \tag{74}
\]
Each singlet contributes one. The remaining qubits share a uniform success probability on \([0,1]\), so their binomial mixture is uniform. The even centered moments of order \(2j\) are polynomials of degree at most \(j\) in \(h_r\), and the odd moments vanish. Indeed with \(b=n+1-2r\),
\[
       \mathbb E_{\sigma_r}e^{s(Y-n/2)}
             =\frac{\sinh(bs/2)}{b\sinh(s/2)},\qquad
       b^2=(n+1)^2-4h_r.                                       \tag{75}
\]
Conditionally on \(Y\) the binary list is exchangeable. The probability of a given list on \(t\) positions with \(a\) ones is the expectation of
\(Y^{\underline a}(n-Y)^{\underline{t-a}}/n^{\underline t}\),
where the underline denotes a falling factorial. This is a polynomial test of degree \(t\).

It follows that two mixtures of the \(\sigma_r\) matching the moments of \(h_r\) through \(d\) agree on all these lists in every common basis. They therefore have identical \(t\)-body density matrices. For detail, expectations of Pauli products on distinct slots form symmetric multilinear forms in the chosen axes by permutation invariance. The common-axis lists give the diagonal values of every such form of degree at most \(t\). Polarization gives the full forms, and the Pauli products with identities span the operator space. The converse holds for arbitrary states by the locality of \(H^j\).

Finally on the finite spectrum the distance in supremum norm from \({\bf1}_{r=0}\) to the space of the stated polynomials is the largest pairing with a signed measure of \(\ell^1\) norm at most one annihilating that space. This is finite-dimensional norm duality. Constants belong to the space, so a norm-one optimizer has positive and negative masses \(1/2\) each. Doubling the parts gives two matching probability laws. If the distance is zero there is nothing to prove. The realization by (74)--(75) proves (73).

\par\Needspace{8\baselineskip}\place{smallcase}
\smallheading{An exact example.}
Let \(m=\lfloor n/2\rfloor\), \(n\ge4\). For \(t=2,3\) the qubit ambiguity is exactly \(1-n/h_m\). Indeed a common mean of \(H\) costs at least \(n\) times the nonzero mass of the law with smaller symmetric weight, and at most \(h_m\) times the nonzero mass of the other. The bound is attained by
\[
         (1-n/h_m)\sigma_0+(n/h_m)\sigma_m,\qquad \sigma_1 .
\]
For \(n=64\), \(h_m=1056\), so the first preparation chooses no pairs with probability \(31/33\) and thirty-two singlets with probability \(2/33\). The second always chooses one singlet. Both include the permutation and rotation averages in the definition of \(\sigma_r\). The symmetric weights are exactly \(31/33\) and zero. The limiting spatial distance in (72) is a separate asymptotic assertion.

\Needspace{10\baselineskip}
\section*{X.3.\enspace Two preparations with the same marginals}\label{singlet}

The lower bound in (71) requires two additional features of the moment construction. The spectrum is quadratic in \(r\), and the two probability laws must keep \(\mathbb E h_r/n\) bounded in order to use Theorem F. We adapt the use of square nodes in the dual polynomial for OR of \v{S}palek~\cite{spalek}. Two small nodes will control the first moments.

Put \(L=d\ge1\). First suppose \(n\ge1024L^2\). Let
\[
    K=\left\lfloor\frac{n}{64L^2}\right\rfloor,\qquad
    a=\lfloor K/2\rfloor,\qquad
    \mathcal R=\{0,1,a\}\cup\{Kj^2:1\le j\le L\}.
\]
All nodes are distinct and at most \(n/64\). Take real signed weights \(w_r\) proportional to \(\prod_{s\in\mathcal R,\ s\ne r}(h_r-h_s)^{-1}\), normalized by \(w_0=1\). They annihilate every polynomial in \(h_r\) of degree at most \(L+1\), by the leading coefficient in Lagrange interpolation. The signs alternate in increasing order. We shall use
\[
         |w_1|\le C,\qquad |w_a|\le C/K,\qquad
                        |w_{Kj^2}|\le C/(Kj^4).                  \tag{76}
\]
For \(r>0\),
\[
 |w_r|=\prod_{s\in\mathcal R\setminus\{0,r\}}
              \frac{s}{|s-r|}\,\frac{n+1-s}{n+1-s-r}.
\]
The product of the second factors is at most \(\exp(2(L+1)r/n)\). For \(r=1,a\) this is bounded. The first factors from the square nodes then have bounded product by summability of \(j^{-2}\) and \(a/K\le1/2\). The factor from \(1\) at \(r=a\) is \(1/(a-1)\). This proves the first two bounds.

At \(r=Kj^2\) the two first factors from \(1,a\) contribute at most \(C/(Kj^4)\). The product from the other square nodes is
\[
        \prod_{i\ne j}\frac{i^2}{|i^2-j^2|}
           = \frac{2(L!)^2}{(L+j)!(L-j)!}
           \le 2\exp(-j^2/(2L)).
\]
The inequality follows by multiplying \((L-b+1)/(L+b)\) for \(1\le b\le j\). Since \(2(L+1)K/n\le1/(16L)\), this decay absorbs the second factors. This proves (76).

Normalize the positive and negative parts separately. The common mass before normalization is between \(1\) and \(1+C/K\), because \(w_1<0\). The positive law has probability at least \(1-C/K\) at zero, the negative law none. Both have bounded mean \(r\), by (76) and \(\sum j^{-2}<\infty\). In particular their defects are bounded by (52). The mixtures of the corresponding \(\sigma_r\) have exactly matching marginals through \(t\) by X.2. Since \(1/K=O(t^2/n)\), this proves the lower bound in the indicated range. Outside it increase the absolute constant so the lower bound is nonpositive and use the same \(\sigma_1\) on both sides.

For \(t=o(\sqrt n)\) use these states, replacing \(t\) by \(\max(t,2)\) if necessary. Their symmetric weights tend to one and zero. Equations (51) and (22), or Part I directly for the distance between \(p_I\) and \(q_I\), now give (72). When \(t/\sqrt n\to\infty\), the upper bound in (71) tends to zero and (51) applies to every prescribed pair of bounded defect. This proves Theorem I.

\Needspace{11\baselineskip}
\section*{X.4.\enspace What all optical correlations determine}\label{correlation}

For a circuit \(V\) let \(P_{\rho,V}^{[s]}\) be the law of the counts after retaining a uniform subset of \(s\) of the detected photons. There are no physical losses in the definition. These laws for \(s\le t\) are equivalent to all factorial count moments of total order at most \(t\), since for \(|y|=s\)
\[
 P_{\rho,V}^{[s]}(y)=\binom ns^{-1}
          \mathbb E_{x\sim P_{\rho,V}}\prod_j\binom{x_j}{y_j}.
\]

\par\Needspace{9\baselineskip}\place{optical}
\startresult{Theorem K}
For \(M\ge n\), agreement of \(P_{\rho,V}^{[s]}\) and \(P_{\tau,V}^{[s]}\) for all \(V\in U(M)\) and all \(s\le t\) is equivalent to
\[
       \operatorname{Tr}(\rho R_\pi)=\operatorname{Tr}(\tau R_\pi)
        \quad\text{for all }\pi\text{ moving at most }t
                                         \text{ input positions}. \tag{77}
\]
Consequently (71) and the exact qubit formula (73) hold also when the matching requirement is equality of all these optical correlations. The two preparations in (72) agree on every such correlation in every circuit.
\end{statement}

\par\Needspace{7\baselineskip}\place{opticalproof}
First suppose (77). A uniform \(s\)-particle reduction of the symmetrized input is the uniform mixture over \(s\)-subsets of the occupied inputs, with the internal state on each subset given by its marginal. Indeed in the ordered symmetrization, tracing the other spatial slots forces the two lists of discarded input labels to coincide, by orthogonality. Summing those lists leaves equal weights for all retained subsets. Reduction commutes with applying the same spatial unitary in each slot. By (43) the effect on each retained subset is a linear combination of permutations supported there. This proves equality of the correlations.

Conversely choose a permutation moving a set \(S\) of \(s\le t\) inputs. Work entirely inside those \(s\) modes, keeping all others fixed. Exactly \(s\) photons are detected there. For a count vector \(y\) confined to those modes with \(|y|=s\), the full probability of that local record is \(\binom ns P_{\rho,V}^{[s]}(y)\), since exactly one \(s\)-subset retains all photons in the block. Thus the correlations determine the full local law for every interferometer on that block.

For Fourier measurements of cycle invariants on product inputs see \cite{gram}. Let \(W\) be the spatial permutation matrix of the chosen permutation and write its spectral decomposition on the block as \(W=V^*\operatorname{diag}(\zeta_j)V\). Use this \(V\) as interferometer. The expectation of \(\prod_{j\in S}\zeta_j^{x_j}\) in its local count law is the expectation of the second quantization of \(W\) in the input. This follows by conjugating the diagonal count observable. On singly occupied input modes, permuting the modes implements precisely the corresponding permutation of internal factors, as is seen by permuting their creation operators. Using the inverse permutation if necessary gives (77). Both real and imaginary parts are determined by the same probabilities.

The polynomial upper bound in X.2 only used expectations of products of at most \(d\) swaps, each moving at most \(2d\) positions. The converse constructions in X.2--X.3 match full marginals and therefore also (77). This proves Theorem K. The optical statement assumes exact probabilities and allows the choice of circuit. It gives no bound on the number of repetitions needed to estimate the moments.

For example one can keep the two preparations in (72) fixed as the interferometer varies. All their correlation functions through order \(t\) coincide identically as functions of the circuit. Yet for a Haar draw the optimal success probability for discriminating the two full count laws with equal prior probabilities tends to \((1+1/e)/2\). This follows from the total variation formula for binary testing. The decision attaining it may require the full likelihood table.

\Needspace{13\baselineskip}
\section*{Open question}\label{question}
\noindent\textit{For \(t/\sqrt n\to c\in(0,\infty)\), what is the limiting ambiguity in (73)? Does allowing arbitrary internal dimension change the limit?}

The construction in X.3 keeps the mean defect bounded even while matching the local data. At the critical scale, the extremal measures of (73) need not satisfy this additional constraint by duality alone. Determining their tails would also address how closely the optical distance in Theorem F follows the extremal symmetric weight difference in that range.
\section*{Acknowledgments}
The author used ChatGPT in the exploration and development of proofs, in literature searches and in preparing the manuscript.

\end{document}